\documentclass[11pt,twoside]{amsart}

\calclayout
\allowdisplaybreaks
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[english]{babel}
\usepackage{amssymb,mathtools}
\usepackage[alphabetic,initials]{amsrefs}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{longtable,array}
\usepackage[dvipsnames]{xcolor}
\usepackage[
  hypertexnames=false,
  colorlinks=true,
  linkcolor=black,
  anchorcolor=black,
  citecolor=black,
  urlcolor=black,
  filecolor=black
]{hyperref}
\usepackage[capitalise]{cleveref}

\usepackage{tikz}
\tikzset{
  dyn/.style={x=10mm,y=8.5mm,baseline=-0.6ex},
  bond/.style={line width=.45pt},
  att/.style={line width=.45pt,densely dotted},
  ev/.style={circle,draw,fill=white,inner sep=0pt,minimum size=2.7mm,line width=.45pt},
  evd/.style={circle,draw,double,double distance=.6pt,fill=white,inner sep=0pt,minimum size=2.1mm,line width=.45pt},
  ob/.style={circle,draw,fill=black,inner sep=0pt,minimum size=2.7mm,line width=.45pt},
  ox/.style={circle,draw,fill=white,inner sep=0pt,minimum size=2.7mm,line width=.45pt,
     path picture={\draw[line width=.45pt] (path picture bounding box.south west)--(path picture bounding box.north east)
                   (path picture bounding box.north west)--(path picture bounding box.south east);}},
  sq/.style={rectangle,draw,fill=white,inner sep=0pt,minimum size=3.1mm,line width=.45pt,font=\tiny},
  lab/.style={inner sep=0pt,font=\tiny},
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\numberwithin{table}{section}
\numberwithin{figure}{section}

\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/example/begin}{\crefalias{theorem}{example}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}

\theoremstyle{plain}
\newtheorem{introtheorem}{Theorem}

\crefname{introtheorem}{Theorem}{Theorems}

\newcommand{\one}{\mathbf{1}}
\newcommand{\Ver}[1]{\operatorname{Ver}_{#1}}

\renewcommand{\Vec}{\mathsf{Vec}}
\newcommand{\sVec}{\mathsf{sVec}}
\newcommand{\fg}{\mathfrak{g}}
\newcommand{\fh}{\mathfrak{h}}
\newcommand{\ft}{\mathfrak{t}}
\newcommand{\ff}{\mathfrak{f}}
\newcommand{\fn}{\mathfrak{n}}
\newcommand{\fv}{\mathfrak{v}}
\newcommand{\fl}{\mathfrak{l}}
\newcommand{\sS}{\mathsf{S}}
\newcommand{\dslash}{/\!\!/}
\newcommand{\fsl}{\mathfrak{sl}}
\newcommand{\fgl}{\mathfrak{gl}}
\newcommand{\fso}{\mathfrak{so}}
\newcommand{\fsp}{\mathfrak{sp}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\ttV}{\mathtt{V}}
\newcommand{\F}{\mathbb{F}_5}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{Z}_{\geq0}}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\tr}{tr}

\newcommand{\cl}{\mathrm{cl}}

\newcommand{\dynSlWord}{\begin{tikzpicture}[dyn]\draw[att] (0.500,-0.950)--(0.000,0.000);\draw[att] (0.500,-0.950)--(1.000,0.000);\draw[att] (1.500,-0.950)--(1.000,0.000);\draw[att] (1.500,-0.950)--(2.000,0.000);\draw[bond] (0.000,0.000)--(1.000,0.000);\node[lab] at (0.500,0.360) {$4$};\draw[bond] (1.000,0.000)--(2.000,0.000);\node[lab] at (1.500,0.360) {$1$};\draw[bond] (2.000,0.000)--(3.000,0.000);\node[lab] at (2.500,0.360) {$3$};\node[ev] at (0.000,0.000) {};\node[lab] at (0.000,0.360) {$4$};\node[ox] at (1.000,0.000) {};\node[lab] at (1.000,0.360) {$0$};\node[ev] at (2.000,0.000) {};\node[lab] at (2.000,0.360) {$1$};\node[ox] at (3.000,0.000) {};\node[lab] at (3.000,0.360) {$0$};\node[sq] at (0.500,-0.950) {$3$};\node[sq] at (1.500,-0.950) {$2$};\end{tikzpicture}}
\newcommand{\dynSoB}{\begin{tikzpicture}[dyn]\draw[att] (0.500,-0.950)--(0.000,0.000);\draw[att] (0.500,-0.950)--(1.000,0.000);\draw[att] (1.500,-0.950)--(1.000,0.000);\draw[att] (1.500,-0.950)--(2.000,0.000);\draw[bond] (0.000,0.000)--(1.000,0.000);\node[lab] at (0.500,0.360) {$4$};\draw[bond] (1.000,-0.037)--(2.000,-0.037);\draw[bond] (1.000,0.037)--(2.000,0.037);\draw[bond] (1.430,0.150)--(1.570,0.000)--(1.430,-0.150);\node[lab] at (1.500,0.360) {$1$};\node[ev] at (0.000,0.000) {};\node[lab] at (0.000,0.360) {$4$};\node[ox] at (1.000,0.000) {};\node[lab] at (1.000,0.360) {$0$};\node[ob] at (2.000,0.000) {};\node[lab] at (2.000,0.360) {$4$};\node[sq] at (0.500,-0.950) {$3$};\node[sq] at (1.500,-0.950) {$2$};\end{tikzpicture}}

\newcommand{\dynSoOneX}{\begin{tikzpicture}[dyn]\draw[att] (0.500,-0.950)--(0.000,0.000);\draw[att] (0.500,-0.950)--(1.000,0.000);\draw[att] (1.500,-0.950)--(1.000,0.000);\draw[att] (1.500,-0.950)--(2.000,0.000);\draw[att] (1.790,-0.950)--(2.000,0.000);\draw[att] (2.210,-0.950)--(2.000,0.000);\draw[bond] (0.000,0.000)--(1.000,0.000);\node[lab] at (0.500,0.360) {$4$};\draw[bond] (1.000,-0.037)--(2.000,-0.037);\draw[bond] (1.000,0.037)--(2.000,0.037);\draw[bond] (1.430,0.150)--(1.570,0.000)--(1.430,-0.150);\node[lab] at (1.500,0.360) {$1$};\node[ox] at (0.000,0.000) {};\node[lab] at (0.000,0.360) {$3$};\node[ox] at (1.000,0.000) {};\node[lab] at (1.000,0.360) {$0$};\node[evd] at (2.000,0.000) {};\node[lab] at (2.000,0.360) {$4$};\node[sq] at (0.500,-0.950) {$3$};\node[sq] at (1.500,-0.950) {$2$};\node[sq] at (1.790,-0.950) {$3$};\node[sq] at (2.210,-0.950) {$3$};\end{tikzpicture}}
\newcommand{\dynSoC}{\begin{tikzpicture}[dyn]\draw[att] (1.500,-0.950)--(2.000,0.000);\draw[att] (1.500,-0.950)--(1.000,0.000);\draw[bond] (2.000,0.000)--(1.000,0.000);\node[lab] at (1.500,0.360) {$1$};\draw[bond] (1.000,0.037)--(0.000,0.037);\draw[bond] (1.000,-0.037)--(0.000,-0.037);\draw[bond] (0.430,-0.150)--(0.570,0.000)--(0.430,0.150);\node[lab] at (0.500,0.360) {$4$};\node[ev] at (2.000,0.000) {};\node[lab] at (2.000,0.360) {$1$};\node[ox] at (1.000,0.000) {};\node[lab] at (1.000,0.360) {$2$};\node[ev] at (0.000,0.000) {};\node[lab] at (0.000,0.360) {$2$};\node[sq] at (1.500,-0.950) {$2$};\end{tikzpicture}}
\newcommand{\dynSoD}{\begin{tikzpicture}[dyn]\draw[att] (2.000,-0.950)--(2.000,0.000);\draw[att] (1.500,-0.950)--(2.000,0.000);\draw[att] (1.500,-0.950)--(1.000,0.000);\draw[bond] (2.000,0.000)--(1.000,0.000);\node[lab] at (1.500,0.360) {$3$};\draw[bond] (1.000,0.000)--(0.000,0.000);\node[lab] at (0.500,0.360) {$1$};\draw[bond] (1.000,0.000)--(1.000,1.000);\node[lab] at (1.240,0.550) {$1$};\node[ox] at (2.000,0.000) {};\node[lab] at (2.000,0.360) {$0$};\node[ox] at (1.000,0.000) {};\node[lab] at (0.680,-0.300) {$1$};\node[ev] at (0.000,0.000) {};\node[lab] at (0.000,0.360) {$3$};\node[ev] at (1.000,1.000) {};\node[lab] at (1.000,1.360) {$3$};\node[sq] at (2.000,-0.950) {$4$};\node[sq] at (1.500,-0.950) {$1$};\end{tikzpicture}}

\newcommand{\dyngc}{\begin{tikzpicture}[dyn]\draw[bond] (0.000,-0.075)--(1.000,-0.075);\draw[bond] (0.000,0.000)--(1.000,0.000);\draw[bond] (0.000,0.075)--(1.000,0.075);\draw[bond] (0.570,0.170)--(0.430,0.000)--(0.570,-0.170);\node[lab] at (0.500,0.360) {$3$};\node[ev] at (0.000,0.000) {};\node[lab] at (0.000,0.360) {$3$};\node[ev] at (1.000,0.000) {};\node[lab] at (1.000,0.360) {$4$};\end{tikzpicture}}
\newcommand{\dynVcb}{\begin{tikzpicture}[dyn]\draw[att] (0.790,-0.950)--(1.000,0.000);\draw[att] (1.210,-0.950)--(1.000,0.000);\draw[bond] (0.000,-0.075)--(1.000,-0.075);\draw[bond] (0.000,0.000)--(1.000,0.000);\draw[bond] (0.000,0.075)--(1.000,0.075);\draw[bond] (0.430,0.170)--(0.570,0.000)--(0.430,-0.170);\node[lab] at (0.500,0.360) {$1$};\node[ev] at (0.000,0.000) {};\node[lab] at (0.000,0.360) {$3$};\node[ev] at (1.000,0.000) {};\node[lab] at (1.000,0.360) {$1$};\node[sq] at (0.790,-0.950) {$4$};\node[sq] at (1.210,-0.950) {$4$};\end{tikzpicture}}
\newcommand{\dynVcc}{\begin{tikzpicture}[dyn]\draw[att] (0.790,-0.950)--(1.000,0.000);\draw[att] (1.210,-0.950)--(1.000,0.000);\draw[att] (0.000,-0.950)--(0.000,0.000);\draw[att] (0.500,-0.950)--(0.000,0.000);\draw[att] (0.500,-0.950)--(1.000,0.000);\draw[bond] (0.000,-0.075)--(1.000,-0.075);\draw[bond] (0.000,0.000)--(1.000,0.000);\draw[bond] (0.000,0.075)--(1.000,0.075);\draw[bond] (0.430,0.170)--(0.570,0.000)--(0.430,-0.170);\node[lab] at (0.500,0.360) {$2$};\node[ev] at (0.000,0.000) {};\node[lab] at (0.000,0.360) {$1$};\node[evd] at (1.000,0.000) {};\node[lab] at (1.000,0.360) {$2$};\node[sq] at (0.790,-0.950) {$1$};\node[sq] at (1.210,-0.950) {$4$};\node[sq] at (0.000,-0.950) {$4$};\node[sq] at (0.500,-0.950) {$4$};\end{tikzpicture}}

\newcommand{\dynfe}{\begin{tikzpicture}[dyn]\draw[bond] (0.000,0.000)--(1.000,0.000);\node[lab] at (0.500,0.360) {$4$};\draw[bond] (1.000,-0.037)--(2.000,-0.037);\draw[bond] (1.000,0.037)--(2.000,0.037);\draw[bond] (1.570,0.150)--(1.430,0.000)--(1.570,-0.150);\node[lab] at (1.500,0.360) {$3$};\draw[bond] (3.000,0.000)--(2.000,0.000);\node[lab] at (2.500,0.360) {$3$};\node[ev] at (0.000,0.000) {};\node[lab] at (0.000,0.360) {$2$};\node[ev] at (1.000,0.000) {};\node[lab] at (1.000,0.360) {$2$};\node[ev] at (3.000,0.000) {};\node[lab] at (3.000,0.360) {$4$};\node[ev] at (2.000,0.000) {};\node[lab] at (2.000,0.360) {$4$};\end{tikzpicture}}

\newcommand{\dynVeb}{\begin{tikzpicture}[dyn]\draw[att] (2.000,-0.950)--(2.000,0.000);\draw[att] (3.000,-0.950)--(3.000,0.000);\draw[att] (2.500,-0.950)--(3.000,0.000);\draw[att] (2.500,-0.950)--(2.000,0.000);\draw[bond] (0.000,0.000)--(1.000,0.000);\node[lab] at (0.500,0.360) {$4$};\draw[bond] (1.000,-0.037)--(2.000,-0.037);\draw[bond] (1.000,0.037)--(2.000,0.037);\draw[bond] (1.430,0.150)--(1.570,0.000)--(1.430,-0.150);\node[lab] at (1.500,0.360) {$4$};\draw[bond] (3.000,0.000)--(2.000,0.000);\node[lab] at (2.500,0.360) {$2$};\node[ev] at (0.000,0.000) {};\node[lab] at (0.000,0.360) {$2$};\node[ev] at (1.000,0.000) {};\node[lab] at (1.000,0.360) {$2$};\node[ev] at (3.000,0.000) {};\node[lab] at (3.000,0.360) {$1$};\node[ev] at (2.000,0.000) {};\node[lab] at (2.000,0.360) {$1$};\node[sq] at (2.000,-0.950) {$4$};\node[sq] at (3.000,-0.950) {$4$};\node[sq] at (2.500,-0.950) {$4$};\end{tikzpicture}}

\newcommand{\dynVgb}{\begin{tikzpicture}[dyn]\draw[att] (3.000,-0.950)--(3.000,0.000);\draw[bond] (0.000,0.000)--(1.000,0.000);\node[lab] at (0.500,0.360) {$4$};\draw[bond] (5.000,0.000)--(4.000,0.000);\node[lab] at (4.500,0.360) {$4$};\draw[bond] (2.000,0.000)--(1.000,0.000);\node[lab] at (1.500,0.360) {$4$};\draw[bond] (2.000,0.000)--(3.000,0.000);\node[lab] at (2.500,0.360) {$4$};\draw[bond] (4.000,0.000)--(3.000,0.000);\node[lab] at (3.500,0.360) {$4$};\node[ev] at (0.000,0.000) {};\node[lab] at (0.000,0.360) {$2$};\node[ev] at (5.000,0.000) {};\node[lab] at (5.000,0.360) {$2$};\node[ev] at (2.000,0.000) {};\node[lab] at (2.000,0.360) {$2$};\node[ev] at (4.000,0.000) {};\node[lab] at (4.000,0.360) {$2$};\node[ev] at (1.000,0.000) {};\node[lab] at (1.000,0.360) {$2$};\node[ox] at (3.000,0.000) {};\node[lab] at (3.000,0.360) {$4$};\node[sq] at (3.000,-0.950) {$4$};\end{tikzpicture}}
\newcommand{\dyneh}{\begin{tikzpicture}[dyn]\draw[bond] (3.000,1.000)--(3.000,0.000);\node[lab] at (3.240,0.550) {$4$};\draw[bond] (0.000,0.000)--(1.000,0.000);\node[lab] at (0.500,0.360) {$4$};\draw[bond] (5.000,0.000)--(4.000,0.000);\node[lab] at (4.500,0.360) {$4$};\draw[bond] (2.000,0.000)--(1.000,0.000);\node[lab] at (1.500,0.360) {$4$};\draw[bond] (2.000,0.000)--(3.000,0.000);\node[lab] at (2.500,0.360) {$4$};\draw[bond] (4.000,0.000)--(3.000,0.000);\node[lab] at (3.500,0.360) {$4$};\node[ev] at (3.000,1.000) {};\node[lab] at (3.000,1.360) {$2$};\node[ev] at (0.000,0.000) {};\node[lab] at (0.000,0.360) {$2$};\node[ev] at (5.000,0.000) {};\node[lab] at (5.000,0.360) {$2$};\node[ev] at (2.000,0.000) {};\node[lab] at (2.000,0.360) {$2$};\node[ev] at (4.000,0.000) {};\node[lab] at (4.000,0.360) {$2$};\node[ev] at (1.000,0.000) {};\node[lab] at (1.000,0.360) {$2$};\node[ev] at (3.000,0.000) {};\node[lab] at (3.000,-0.380) {$2$};\end{tikzpicture}}


\begin{document}

\title[Strongly semisimple Lie algebras in $\Ver5$]{Classification of strongly semisimple\\ Lie algebras in $\Ver5$}

% AUTHORS: to be filled in.

\begin{abstract}
We classify the Lie algebras with non-degenerate Killing form in the Verlinde category $\Ver5$ over an algebraically closed field of characteristic $5$. The simple ones are the algebras $\fsl(Y)$ and $\fso(W)$, and $39$ exceptional algebras of rank at most $7$: $\mathfrak g_2$, $\mathfrak f_4$, $\mathfrak e_6$, $\mathfrak e_7$, $G(3)$, $F(4)$ and $33$ algebras that do not lie in $\sVec$. Each of these algebras is the contragredient Lie algebra of a Dynkin diagram whose nodes are the simple roots and the simple factors $\fsl(L_2)$ of the Cartan subalgebra, and whose labels are the entries of the inverse Killing form, which lie in $\F$. Two diagrams give the same algebra exactly when they are related by the reflections of a finite Weyl groupoid. The $33$ new algebras are the semisimplifications of $\mathfrak g_2$, $\mathfrak f_4$, $\mathfrak e_6$, $\mathfrak e_7$, $G(3)$ and $F(4)$ at Levi subalgebras of type $A_1^aA_2^b$, and their diagrams are obtained from the classical ones by contracting the components of the Levi subalgebra to squares. The completeness of the list is computer-assisted and uses the classification of finite Weyl groupoids by Cuntz and Heckenberger.
\end{abstract}

\maketitle

\section{Introduction}

Let $\Bbbk$ be an algebraically closed field of characteristic $5$. Following \cite{ACEOPS}, a Lie algebra in a symmetric tensor category over $\Bbbk$ is called \emph{strongly semisimple} if its Killing form is non-degenerate. The strongly semisimple Lie algebras over $\Bbbk$ are the products of
\begin{align*}
&\fsl_n\ (5\nmid n), & &\fso_n\ (n\not\equiv 2), & &\fsp_{2n}\ (n\not\equiv 4), & &\mathfrak g_2,\ \mathfrak f_4,\ \mathfrak e_6,\ \mathfrak e_7,
\end{align*}
with congruences modulo $5$; see \cites{BZ,Sel}. For Lie superalgebras the corresponding list is that of Kac \cite{Kac}: $\fsl(m|n)$, $\mathfrak{osp}(m|2n)$, $G(3)$ and $F(4)$, under the analogous restrictions on $m-n$ and $m-2n$. In both settings the Cartan subalgebra is a torus, the root spaces are lines, and a Dynkin diagram records the pairings of the simple roots.

The category $\Ver5=\Ver5^+\boxtimes\sVec$ is the next case. It has four simple objects $\one$, $X=L_3$, $\Pi=L_4$ and $\Pi X=L_2$, with $X\otimes X=\one\oplus X$, and by \cite{CEO} it receives a fiber functor from every Frobenius exact symmetric tensor category of moderate growth over $\Bbbk$. Strongly semisimple Lie algebras in $\Ver5$ are products of simple ones \cite{ACEOPS}*{Theorem 4.10}, and by \cite{SC} they have split Cartan subalgebras, all conjugate, and a root space decomposition. The difference with $\Vec$ and $\sVec$ is that a split Cartan subalgebra is no longer abelian: it has the form
\[
 \fh=\ft\oplus\ff_1\oplus\dots\oplus\ff_m,\qquad \ff_u\cong\ff\coloneqq\fsl(L_2),
\]
with $\ft$ a torus, and the root spaces are simple $\fh$-modules, usually not lines. The \emph{rank} of $\fg$ is $\dim\ft$.

\begin{introtheorem}\label{thm:A}
A Lie algebra in $\Ver5$ is strongly semisimple if and only if it is a finite product of simple strongly semisimple Lie algebras. Up to isomorphism, the latter are:
\begin{enumerate}[leftmargin=*,label=\rm{(\alph*)}]
\item $\fsl(Y)$, where $Y\in\Ver5$ is not invertible and $\dim Y\neq0$;
\item $\fso(W)$, where $W\in\Ver5$ carries a non-degenerate symmetric form, $\dim W\neq2$ and $W\notin\{\one,\ \one\oplus X,\ 2\,\Pi X,\ 4\cdot\one\}$;
\item $39$ exceptional Lie algebras of rank at most $7$: the Lie algebras $\mathfrak g_2$, $\mathfrak f_4$, $\mathfrak e_6$, $\mathfrak e_7$, the Lie superalgebras $G(3)$, $F(4)$, and $33$ Lie algebras $\fv_{r,k}$ of rank $r$ that do not lie in $\sVec$, listed in \Cref{tab:exceptional}.
\end{enumerate}
The algebras in \textup{(c)} are pairwise non-isomorphic and not isomorphic to those in \textup{(a)}, \textup{(b)}. The isomorphisms among \textup{(a)} and \textup{(b)} are $\fsl(Y)\cong\fsl(\Pi Y)$ and
\begin{align*}
&\fsl(X)\cong\fso(X), &
&\fsl(2\cdot\one)\cong\fso(3\cdot\one)\cong\fso(2\,\Pi),\\
&\fsl(\one\oplus X)\cong\fso(2X)\cong\fso(2\cdot\one\oplus X), &
&\fsl(2X)\cong\fso(3\cdot\one\oplus X),\\
&\fso(\one\oplus2\,\Pi X)\cong\fso(X\oplus2\,\Pi), &
&\fsl(2\cdot\one\oplus\Pi)\cong\fso(2\cdot\one\oplus2\,\Pi),\\
&\fsl(2\cdot\one\oplus\Pi X)\cong\fso(2\cdot\one\oplus2\,\Pi X), &
&\fso(5\cdot\one)\cong\fso(4\,\Pi),\\
&\fso(5\cdot\one\oplus X)\cong\fso(4\,\Pi X), &
&\fsl(4\cdot\one)\cong\fso(6\cdot\one).
\end{align*}
\end{introtheorem}

Here $\dim$ is the categorical dimension, with values in $\F$: $\dim X=3$, $\dim\Pi=-1$, $\dim\Pi X=2$. A non-degenerate symmetric form on $W$ exists exactly when $\Pi$ and $\Pi X$ have even multiplicity in $W$, and is then unique up to isomorphism. Symplectic algebras are included in (b), since $\fsp(W)=\fso(\Pi W)$. The algebra $\ff=\fsl(X)$ is the only simple one of rank zero.

\Cref{tab:counts} gives the number of simple strongly semisimple Lie algebras of each rank up to $7$. In rank at least $8$ there are only the two classical families.

\begin{table}[ht]
\centering
\begin{tabular}{l|rrrrrrr}
rank & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$\\\hline
in $\Vec$ & $1$ & $3$ & $2$ & $3$ & $4$ & $4$ & $5$\\
in $\sVec$ & $2$ & $5$ & $8$ & $12$ & $13$ & $15$ & $18$\\
in $\Ver5$ & $13$ & $46$ & $88$ & $141$ & $217$ & $318$ & $451$\\
of which exceptional & $4$ & $11$ & $11$ & $7$ & $3$ & $2$ & $1$
\end{tabular}
\smallskip
\caption{Simple strongly semisimple Lie algebras in characteristic $5$, by rank. Each row includes the previous one.}\label{tab:counts}
\end{table}

Already in rank one, where $\Vec$ has $\fsl_2$ and $\sVec$ adds $\mathfrak{osp}(1|2)$, there are thirteen algebras; see \Cref{fig:rank-one}.

\subsection*{Dynkin diagrams}
Let $\fg$ be strongly semisimple of rank $r$, with a split Cartan subalgebra $\fh=\ft\oplus\bigoplus_{u}\ff_u$ and a base $\alpha_1,\dots,\alpha_r$ of its root system. Each simple root space is determined by a parity $\varepsilon_i$ and by the set $J_i$ of factors $\ff_u$ acting on it:
\[
 \fg_{\alpha_i}\cong\Pi^{\varepsilon_i}\otimes X^{\otimes J_i}.
\]
The Killing form restricts to a non-degenerate form on $\ft$, whose dual form on $\ft^*$ we denote by $(\cdot,\cdot)$, and to a multiple $a_u^{-1}K_\ff$ of the Killing form of $\ff$ on each $\ff_u$. The \emph{Dynkin diagram} of $\fg$ with respect to $\fh$ and the base has:
\begin{itemize}[leftmargin=*]
\item a circle for each simple root $\alpha_i$, labelled by $(\alpha_i,\alpha_i)$; it is
\tikz[dyn]{\node[ev] at (0,0) {};} or \tikz[dyn]{\node[evd] at (0,0) {};} if $\varepsilon_i=0$ and
\tikz[dyn]{\node[ox] at (0,0) {};} or \tikz[dyn]{\node[ob] at (0,0) {};} if $\varepsilon_i=1$, the second glyph of each pair meaning that $2\alpha_i$ is a root;
\item a square for each factor $\ff_u$, labelled by $a_u$ and joined by a dotted line to the circles $i$ with $u\in J_i$;
\item a bond between the circles $i$ and $j$, labelled by $(\alpha_i,\alpha_j)$, when $\alpha_i+\alpha_j$ is a root; it is drawn as for Kac--Moody algebras from the Cartan integers $c_{ij}=-\max\{n:\alpha_j+n\alpha_i\text{ is a root}\}$, with $\max(|c_{ij}|,|c_{ji}|)$ lines and an arrow pointing to $i$ if $|c_{ij}|>|c_{ji}|$.
\end{itemize}
Without squares and odd circles this is the Dynkin diagram of a simple Lie algebra, and without squares it is Kac's diagram of a contragredient Lie superalgebra. The squares are the new feature: they record the non-abelian part of the Cartan subalgebra, and the number of squares attached to a circle is the number of tensor factors $X$ in the root space. Write $\cD=(\varepsilon,J,G,a)$ for the combinatorial content of the diagram, where $G=((\alpha_i,\alpha_j))$, and $\fg(\cD)$ for the contragredient Lie algebra of \cite{APS} built from it (\Cref{def:datum}).

\begin{figure}[ht]
\centering
\begin{tabular}{*{7}{c}}
\begin{tikzpicture}[dyn]
\node[ev] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$3$};
\end{tikzpicture} & \begin{tikzpicture}[dyn]
\draw[att] (0.000,-0.950)--(0.000,0.000);
\node[ev] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$1$};
\node[sq] at (0.000,-0.950) {$2$};
\end{tikzpicture} & \begin{tikzpicture}[dyn]
\draw[att] (-0.210,-0.950)--(0.000,0.000);
\draw[att] (0.210,-0.950)--(0.000,0.000);
\node[ev] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$2$};
\node[sq] at (-0.210,-0.950) {$3$};
\node[sq] at (0.210,-0.950) {$3$};
\end{tikzpicture} & \begin{tikzpicture}[dyn]
\draw[att] (-0.210,-0.950)--(0.000,0.000);
\draw[att] (0.210,-0.950)--(0.000,0.000);
\node[evd] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$3$};
\node[sq] at (-0.210,-0.950) {$3$};
\node[sq] at (0.210,-0.950) {$4$};
\end{tikzpicture} & \begin{tikzpicture}[dyn]
\draw[att] (-0.210,-0.950)--(0.000,0.000);
\draw[att] (0.210,-0.950)--(0.000,0.000);
\node[evd] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$3$};
\node[sq] at (-0.210,-0.950) {$4$};
\node[sq] at (0.210,-0.950) {$1$};
\end{tikzpicture} & \begin{tikzpicture}[dyn]
\draw[att] (-0.420,-0.950)--(0.000,0.000);
\draw[att] (0.000,-0.950)--(0.000,0.000);
\draw[att] (0.420,-0.950)--(0.000,0.000);
\node[evd] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$2$};
\node[sq] at (-0.420,-0.950) {$1$};
\node[sq] at (0.000,-0.950) {$4$};
\node[sq] at (0.420,-0.950) {$4$};
\end{tikzpicture} & \begin{tikzpicture}[dyn]
\node[ob] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$1$};
\end{tikzpicture} \\[2mm]
{\small $\fsl_2$} & {\small $\fsl(\one\oplus X)$} & {\small $\fsl(X\oplus X)$} & {\small $\fso(3X)$} & {\small $\fv_{1,1}$} & {\small $\fso(\one\oplus 3X)$} & {\small $\mathfrak{osp}(1|2)$} \\[3mm]
\begin{tikzpicture}[dyn]
\draw[att] (0.000,-0.950)--(0.000,0.000);
\node[ox] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$4$};
\node[sq] at (0.000,-0.950) {$4$};
\end{tikzpicture} & \begin{tikzpicture}[dyn]
\draw[att] (0.000,-0.950)--(0.000,0.000);
\node[ob] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$3$};
\node[sq] at (0.000,-0.950) {$4$};
\end{tikzpicture} & \begin{tikzpicture}[dyn]
\draw[att] (0.000,-0.950)--(0.000,0.000);
\node[ob] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$2$};
\node[sq] at (0.000,-0.950) {$3$};
\end{tikzpicture} & \begin{tikzpicture}[dyn]
\draw[att] (-0.210,-0.950)--(0.000,0.000);
\draw[att] (0.210,-0.950)--(0.000,0.000);
\node[ob] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$1$};
\node[sq] at (-0.210,-0.950) {$2$};
\node[sq] at (0.210,-0.950) {$4$};
\end{tikzpicture} & \begin{tikzpicture}[dyn]
\draw[att] (-0.420,-0.950)--(0.000,0.000);
\draw[att] (0.000,-0.950)--(0.000,0.000);
\draw[att] (0.420,-0.950)--(0.000,0.000);
\node[ob] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$4$};
\node[sq] at (-0.420,-0.950) {$2$};
\node[sq] at (0.000,-0.950) {$2$};
\node[sq] at (0.420,-0.950) {$2$};
\end{tikzpicture} & \begin{tikzpicture}[dyn]
\draw[att] (-0.420,-0.950)--(0.000,0.000);
\draw[att] (0.000,-0.950)--(0.000,0.000);
\draw[att] (0.420,-0.950)--(0.000,0.000);
\node[ob] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$4$};
\node[sq] at (-0.420,-0.950) {$1$};
\node[sq] at (0.000,-0.950) {$4$};
\node[sq] at (0.420,-0.950) {$4$};
\end{tikzpicture} \\[2mm]
{\small $\fsl(\one\oplus\Pi X)$} & {\small $\fso(\one\oplus 2\Pi X)$} & {\small $\fv_{1,2}$} & {\small $\fv_{1,3}$} & {\small $\fso(\one\oplus X\oplus 2\Pi X)$} & {\small $\fv_{1,4}$} \\[3mm]
\end{tabular}
\caption{The thirteen simple strongly semisimple Lie algebras of rank one in $\Ver5$.}\label{fig:rank-one}
\end{figure}

\begin{introtheorem}\label{thm:B}
Let $\fg$ be a strongly semisimple Lie algebra in $\Ver5$ without simple factors of rank zero, and let $\cD$ be one of its Dynkin diagrams.
\begin{enumerate}[leftmargin=*,label=\rm{(\roman*)}]
\item The labels of $\cD$ lie in $\F$, and $\fg\cong\fg(\cD)$.
\item The root strings of $\fg$, and in particular the Cartan integers $c_{ij}$ and the roots $n\alpha_i$, are computed from the labels of $\cD$ by an explicit recursion (\Cref{prop:recursion}).
\item The Dynkin diagrams of $\fg$ are obtained from $\cD$ by finite sequences of reflections (\Cref{prop:reflection}), which form a finite Weyl groupoid. Two diagrams $\cD$, $\cD'$ satisfy $\fg(\cD)\cong\fg(\cD')$ if and only if they are related by reflections.
\item A labelled diagram $\cD$ is a Dynkin diagram of a strongly semisimple Lie algebra if and only if $\fg(\cD)$ has finite length, its root spaces are simple modules over the Cartan subalgebra, and
\begin{align}\label{eq:intro-trace}
 G^{-1}&=\sum_{\beta\in\varDelta}\dim(\fg_\beta)\,\beta\beta^{t}, &
 a_u^{-1}&=1+\frac1{\dim X}\sum_{\beta\in\varDelta:\ \ff_u\fg_\beta\neq0}\dim(\fg_\beta),
\end{align}
where $\varDelta$ is the set of roots of $\fg(\cD)$ and roots are written in the basis $\alpha_1,\dots,\alpha_r$. Moreover $\fg(\cD)$ has finite length if and only if the Weyl groupoid of $\cD$ is finite and the roots $n\alpha_i$ at each of its objects are finitely many.
\end{enumerate}
\end{introtheorem}

Thus the classification is a classification of diagrams: \Cref{thm:A} lists the reflection classes of connected diagrams satisfying \textup{(iv)}. \Cref{fig:showcase} shows four of the algebras $\fv_{r,k}$ next to $\mathfrak e_7$, $\mathfrak f_4$ and $\mathfrak g_2$.

\begin{figure}[ht]
\centering
\begin{tabular}{c@{\qquad\qquad}c}
\dyneh & \dynVgb\\
$\mathfrak e_7$ & $\fv_{6,1}$\\[4mm]
\dynfe & \dynVeb\\
$\mathfrak f_4$ & $\fv_{4,1}$\\[4mm]
\dyngc & \dynVcb \qquad \dynVcc\\
$\mathfrak g_2$ & $\fv_{2,1}$ \hspace{17mm} $\fv_{2,2}$
\end{tabular}
\caption{Dynkin diagrams of $\mathfrak e_7$, $\mathfrak f_4$, $\mathfrak g_2$ and of four exceptional algebras in $\Ver5$. The algebras $\fv_{4,1}$, $\fv_{2,1}$, $\fv_{2,2}$ have the root systems $F_4$ and $G_2$, with root spaces that are no longer lines.}\label{fig:showcase}
\end{figure}

\subsection*{What is new in \texorpdfstring{$\Ver5$}{Ver5}}
The following phenomena have no counterpart among the strongly semisimple Lie algebras in $\Vec$ and $\sVec$.

\emph{Root multiples.} If $\alpha$ is a root of a Lie superalgebra as above, the only other positive multiple that can be a root is $2\alpha$. In $\Ver5$ the roots on a line are $\alpha,2\alpha,\dots,n\alpha$ with $n\leq4$, and $n=4$ occurs: the rank one algebras $\fv_{1,1}$ and $\fv_{1,3}$ have roots $\pm\alpha,\pm2\alpha,\pm3\alpha,\pm4\alpha$. Root spaces are simple modules over $\fh$, of the form $\Pi^{\varepsilon}\otimes X^{\otimes J}$ with $|J|\leq3$ for real roots.

\emph{Root systems.} The real roots of $\fg$ form a finite root system in the sense of Heckenberger and Yamane \cite{HY}, and Cuntz and Heckenberger classified these \cite{CH}: in rank at least three there are the series $A_r$, $B_r$, a series containing $C_r$ and $D_r$, and $74$ sporadic systems. Lie algebras in $\Vec$ realize four of the sporadic systems, namely $F_4$, $E_6$, $E_7$, $E_8$. Strongly semisimple Lie algebras in $\Ver5$ realize $19$ of them, and $E_8$ is not among these. In rank two there are, besides $A_2$, $B_2$ and $G_2$, a root system with five positive roots, realized by $\fv_{2,10}$, and one with six, realized by four algebras (\Cref{tab:fibres}). Cartan integers reach $-4$, for instance in $\fv_{2,6}$.

\emph{Classical subalgebras.} The unit isotypic component $\fg_{\cl}$ of $\fg$ is a Lie algebra in $\Vec$ with a non-degenerate trace form and maximal torus $\ft$. It is listed in \Cref{tab:exceptional}; for example $\fv_{4,1}\supset\mathfrak f_4$, $\fv_{6,1}\supset\fso_{12}$ and $\fv_{2,2}\supset\mathfrak g_2$.

\subsection*{The proof}
It follows the route proposed in \cite{SC}. By the structure theory of split Cartan subalgebras and the recognition theorem of \cite{SC}, a strongly semisimple Lie algebra is $\fg(\cD)$ for a diagram $\cD$, and the classification of modules over $\fsl(L_2)$ \cite{V} shows that the diagram contains all the data (\Cref{sec:data}). The Jacobi identity in the contragredient quotient gives a recursion for root strings in terms of the Casimir of $\fh$ and the $6j$-symbols of the Fibonacci category (\Cref{sec:strings}); this is the replacement for $\fsl_2$-theory, and it settles rank one. The reflections of \cite{ACEOPS} then act on diagrams, and finiteness of $\fg(\cD)$ becomes finiteness of the Weyl groupoid (\Cref{sec:groupoid}). At this point the real roots of $\cD$ form one of the finite root systems classified by Cuntz and Heckenberger \cites{CH2,CH3,CH}, and we determine the diagrams over each root system (\Cref{sec:proof}). In rank two there are five root systems, because the roots are pairwise non-proportional modulo $5$ and the projective line over $\F$ has six points. For $A_r$, $r\geq3$, all diagrams are those of $\fsl(Y)$: the roots whose root spaces involve a given factor $\ff_u$ form a star in the complete graph on $r+1$ points, and the labels are then forced by two steps of the recursion. For $B_r$, $C_r$, $D_r$ and the series between them, $r\geq4$, this applies to every chain of roots $\pm e_k\pm e_l$, and one more step of the recursion at the last root shows that all diagrams are those of $\fso(W)$. The remaining root systems, namely four of rank two, the series $B$ and $C$ in rank three and the $74$ sporadic ones, are treated one at a time, by finite computations. The identities \eqref{eq:intro-trace} select the strongly semisimple diagrams. The strategy is parallel to Heckenberger's classification of arithmetic root systems \cite{H}.

The computations are described in \Cref{sec:computations}. They are needed for the completeness of the list, not for the existence of the algebras $\fv_{r,k}$, which is the next theorem.

\subsection*{Realizations}
In $\Vec$ and $\sVec$ each exceptional algebra needs a construction of its own, from octonions and Jordan algebras. The $33$ new algebras need none: they are semisimplifications of the six exceptional algebras of $\sVec$, in the sense of \cites{APS1,Kannan}, and their Dynkin diagrams are the classical diagrams with sub-diagrams of type $A_1$ and $A_2$ contracted to squares. We write $\fl\dslash\Sigma$ for the semisimplification of a Lie superalgebra $\fl$ at a set $\Sigma$ of even simple roots whose components are of type $A_1$ or $A_2$, with respect to the root subgroups $\mathrm{SL}_2$ of the components of type $A_1$ and the principal subgroups $\mathrm{SL}_2$ of those of type $A_2$ (\Cref{def:contraction}).

\begin{introtheorem}\label{thm:C}
\begin{enumerate}[leftmargin=*,label=\rm{(\roman*)}]
\item Let $\fl$ be a strongly semisimple Lie superalgebra over $\Bbbk$ and $\Sigma$ as above. Then $\fl\dslash\Sigma$ is strongly semisimple of rank $\operatorname{rank}\fl-|\Sigma|$, its roots are the restrictions of the roots of $\fl$, and its Dynkin diagram is that of $\fl$ with each component of $\Sigma$ contracted to a square, with label $2(\alpha,\alpha)$ for a component of type $A_1$ and $\tfrac12(\alpha,\alpha)$ for one of type $A_2$; the other labels are given in \Cref{def:contraction}, and a square joined to no circle is a factor $\ff$.
\item Each algebra $\fv_{r,k}$ is $\fl\dslash\Sigma$ for $\fl$ one of $\mathfrak e_7$, $\mathfrak e_6$, $\mathfrak f_4$, $\mathfrak g_2$, $F(4)$, $G(3)$, which give $11$, $8$, $5$, $1$, $7$ and $1$ of them (\Cref{tab:foldings}). For $\mathfrak e_7$ and $\mathfrak e_6$ these are all the classes of Levi subalgebras of type $A_1^aA_2^b$, and different classes give non-isomorphic algebras.
\item The algebras $\fsl(Y)$ and $\fso(W)$ are semisimplifications of $\fsl(m|n)$ and $\mathfrak{osp}(m|2n)$ (\Cref{prop:classical-folding}).
\end{enumerate}
Hence every strongly semisimple Lie algebra in $\Ver5$ is the semisimplification of a strongly semisimple Lie superalgebra.
\end{introtheorem}

Part (i) extends to several roots, and to type $A_2$, the semisimplification at one simple root of \cite{APS1}. The algebra $\mathfrak e_8$ does not contribute because its Killing form is degenerate in characteristic $5$. The last assertion is a consequence of \Cref{thm:A}; a direct proof would reduce \Cref{thm:A} to the classification in $\sVec$ (\Cref{rem:unfolding}).

A Lie algebra in $\Ver5$ can also be written as $\fg=\fg_0\oplus\ff\otimes A$ with $\fg_0$ a Lie superalgebra and $A$ a commutative superalgebra. For Lie algebras over a field containing $\fsl_2$ in this way, $A$ is a Jordan algebra. In $\Ver5$ the Jacobi identity only requires that $D(a,b)c-\tfrac12(a(bc)-b(ac))$ be alternating, where $D(a,b)\in\fg_0$ is the component of $[\ff\otimes a,\ff\otimes b]$ (\Cref{prop:coordinate}), and the squares of the Dynkin diagram are orthogonal idempotents of $A$ with sum $1$ (\Cref{prop:idempotents}). For example $\fv_{4,1}=\mathfrak f_4\oplus\ff\otimes\mathbb A$ for the Albert algebra $\mathbb A$, with its three squares a frame of idempotents, and $\fv_{2,1}=\mathfrak g_2\oplus\ff\otimes\mathbb O$ for the octonions, where the alternating map is the associator (\Cref{ex:albert}).

\subsection*{Conventions}
We use the notation of \cite{SC} and \cite{ACEOPS}. All Lie algebras and modules are finite, that is, of finite length in $\Ver5$, unless stated otherwise. We write $\ff=\fsl(L_2)$; as an object $\ff\cong X$. Its Killing form $K_\ff$ is non-degenerate, and every invariant form on $\ff$ is a multiple of it. For $\fg$ strongly semisimple, $\fg_{\cl}$ denotes its unit isotypic component.

\section{Cartan data and Dynkin diagrams}\label{sec:data}

\subsection{Split Cartan subalgebras}
We recall from \cite{SC} what we need.

\begin{theorem}[\cite{SC}]\label{thm:SC}
Let $\fg$ be a strongly semisimple Lie algebra in $\Ver5$, $\fh$ a split Cartan subalgebra and $\ft=\fh_{\cl}$.
\begin{enumerate}[leftmargin=*,label=\rm{(\alph*)}]
\item\label{it:SC-h} There is an orthogonal decomposition into ideals $\fh=\ft\oplus\ff_1\oplus\dots\oplus\ff_m$ with $\ff_u\cong\ff$, and $K_\fg$ is non-degenerate on each summand. The diagonal map $\ff\to\bigoplus_u\ff_u$ composed with the adjoint action is the canonical action $D_\fg$ of $\ff$ on the object $\fg$.
\item\label{it:SC-grading} There are a lattice $Q$ of rank $r=\dim\ft$, with $\ft^*=Q\otimes_{\Z}\Bbbk$, and a $Q$-grading $\fg=\fh\oplus\bigoplus_{\beta\in\varDelta}\fg_\beta$ by $\fh$-submodules, such that $\ft$ acts on $\fg_\beta$ through the image of $\beta$ in $\ft^*$. The Killing form pairs $\fg_\beta$ with $\fg_{-\beta}$.
\item\label{it:SC-simple} Every $\fg_\beta$, $\beta\in\varDelta$, is a simple $\fh$-module.
\item\label{it:SC-mod5} No root lies in $5Q$. If the images in $Q/5Q$ of two roots are proportional, then the roots are proportional in $Q\otimes\mathbb Q$.
\item\label{it:SC-recognition} For every linear form on $Q$ not vanishing on $\varDelta$ there is a basis $\alpha_1,\dots,\alpha_r$ of $Q$ such that the roots that are positive for the form are the roots in $\sum_i\N\alpha_i$. With $\ttV=\bigoplus_i\fg_{\alpha_i}$ and $\rho$ the adjoint action of $\fh$ on $\ttV$, the pair $(\rho,K_\fg|_\fh)$ is a symmetrizable contragredient datum over $\fh$ and $\fg\cong\fg(\rho,K_\fg|_\fh)$ as $Q$-graded Lie algebras.
\item\label{it:SC-conjugacy} Any two split Cartan subalgebras of $\fg$ are conjugate under $\Aut(\fg)$.
\end{enumerate}
Conversely, let $(\rho,\mathtt K)$ be a symmetrizable contragredient datum over a Lie algebra $\fh$ with enough modules and with $\fh_{\cl}$ central. If $\fg=\fg(\rho,\mathtt K)$ has finite length and $K_\fg|_\fh$ is non-degenerate, then $\fg$ is strongly semisimple and $\fh$ is a split Cartan subalgebra.
\end{theorem}
\begin{proof}
\ref{it:SC-h} is \cite{SC}*{Theorem 3.3, Propositions 3.7 and 3.8}; \ref{it:SC-grading} is \cite{SC}*{Theorem 5.3}; \ref{it:SC-simple} is \cite{SC}*{Theorem 6.5}. The first part of \ref{it:SC-mod5} is \cite{SC}*{Theorem 5.3(iii)}. For the second, let $\Sigma$ be the set of roots whose image in $\ft^*$ lies on a given line. Then $L=\fh\oplus\bigoplus_{\xi\in\Sigma}\fg_\xi$ is a subalgebra, because a sum of two elements of $\Sigma$ that is a root lies in $\Sigma$ and no root lies in $5Q$. The torus $T$ of \cite{SC}*{Theorem 4.6} acts on $L$ through a quotient torus of dimension $\operatorname{rank}\Z\Sigma$, which fixes $\fh$, and \cite{SC}*{Lemma 6.2(ii)} with trivial rescalings gives $\operatorname{rank}\Z\Sigma\leq1$. Finally, \ref{it:SC-recognition} is \cite{SC}*{Theorems 7.4 and 7.5, Corollary 7.6}, \ref{it:SC-conjugacy} is \cite{SC}*{Theorem 4.4}, and the converse is \cite{SC}*{Theorem 7.7}.
\end{proof}

\subsection{Anchored modules}
Fix a finite set $U$ and put $\ff^U=\bigoplus_{u\in U}\ff_u$ with $\ff_u=\ff$. For $J\subseteq U$ let $X_J$ be the object $X^{\otimes J}$, on which $\ff_u$ acts through the canonical action on the tensor factor $u$ if $u\in J$, and by zero otherwise. Let $\ft$ be an abelian Lie algebra in $\Vec$ and $\fh=\ft\oplus\ff^U$. For $\chi\in\ft^*$, $\varepsilon\in\{0,1\}$ and $J\subseteq U$ we consider the $\fh$-module
\[
 M(\chi,\varepsilon,J)\coloneqq\Bbbk_\chi\otimes\Pi^{\varepsilon}\otimes X_J ,\qquad \dim M(\chi,\varepsilon,J)=(-1)^{\varepsilon}3^{|J|}.
\]
An $\fh$-module $M$ is \emph{anchored} if $\ft$ acts semisimply and the diagonal copy of $\ff$ in $\ff^U$ acts by the canonical action $D_M$. By \Cref{thm:SC}\ref{it:SC-h}, the restriction to $\fh$ of the adjoint representation of a strongly semisimple Lie algebra is anchored.

\begin{lemma}\label{lem:anchored}
Anchored $\fh$-modules are semisimple, and the simple ones are the modules $M(\chi,\varepsilon,J)$, which are pairwise non-isomorphic. Moreover $M(\chi,\varepsilon,J)^*\cong M(-\chi,\varepsilon,J)$ and
\begin{equation}\label{eq:fusion}
 M(\chi,\varepsilon,J)\otimes M(\psi,\eta,K)\cong\bigoplus_{I\subseteq J\cap K}M\bigl(\chi+\psi,\ \varepsilon+\eta,\ (J\triangle K)\cup I\bigr),
\end{equation}
where $J\triangle K$ is the symmetric difference. In particular this tensor product is multiplicity free.
\end{lemma}
\begin{proof}
Semisimplicity is \cite{SC}*{Proposition 3.8}. By \cite{V}, every $\ff$-module in $\Ver5$ is a direct sum of modules $N\otimes S$, where $N\in\{\one,X\}$ carries the canonical action and $S$ is an object with zero action.
% CHECK: precise statement in [V] for modules that are not compatible with the fundamental group; [V, Theorem 1.2] treats the compatible ones.
Applying this to $\ff_u$ for each $u\in U$ in turn, on the multiplicity objects, an $\ff^U$-module is a direct sum of modules $X_J\otimes S$ with $S$ an object with zero action. The diagonal copy of $\ff$ acts on $X_J\otimes S$ by $D_{X_J}\otimes\id$, which equals $D_{X_J\otimes S}$ exactly when $D_S=0$, that is, when $S\in\sVec$. The remaining assertions follow from $X\otimes X=\one\oplus X$ and $X^*\cong X$ as $\ff$-modules.
\end{proof}

\subsection{Cartan data}

\begin{definition}\label{def:datum}
A \emph{Cartan datum} of rank $r$ is a quadruple $\cD=(\varepsilon,J,G,a)$ consisting of parities $\varepsilon_i\in\{0,1\}$ and subsets $J_i\subseteq U$, $1\leq i\leq r$, of a finite set $U=\bigcup_iJ_i$, a symmetric matrix $G=(g_{ij})\in\Bbbk^{r\times r}$ and scalars $a_u\in\Bbbk^\times$, $u\in U$. Its \emph{realization} consists of:
\begin{itemize}[leftmargin=*]
\item the Lie algebra $\fh_\cD=\ft\oplus\ff^U$, where $\ft$ is an abelian Lie algebra in $\Vec$ with a non-degenerate symmetric form $K_\ft$ and linearly independent $\alpha_1,\dots,\alpha_r\in\ft^*$ such that $(\alpha_i,\alpha_j)=g_{ij}$ for the dual form; we take $\dim\ft=2r-\operatorname{rank}G$, so that the $\alpha_i$ form a basis of $\ft^*$ when $G$ is invertible;
\item the invariant form $K_\cD=K_\ft\oplus\bigoplus_{u\in U}a_u^{-1}K_\ff$ on $\fh_\cD$;
\item the $\fh_\cD$-module $\ttV=\bigoplus_{i=1}^r\ttV_i$ with $\ttV_i=M(\alpha_i,\varepsilon_i,J_i)$.
\end{itemize}
Then $(\ttV,K_\cD)$ is a symmetrizable contragredient datum over $\fh_\cD$, which has enough modules, and we set $\fg(\cD)\coloneqq\fg(\ttV,K_\cD)$, a $Q$-graded Lie algebra in the ind-completion of $\Ver5$, with $Q=\bigoplus_i\Z\alpha_i$. We denote by $\varDelta^\cD\subset Q$ its set of roots and by $\varDelta^\cD_+$ the positive ones.

The datum $\cD$ is \emph{of finite type} if $\fg(\cD)$ has finite length, and \emph{strongly semisimple} if moreover $G$ is invertible and $K_{\fg(\cD)}|_{\fh_\cD}=K_\cD$. Data with $G$ degenerate are needed only as sub-diagrams. We identify data that differ by a bijection of the sets $U$.
\end{definition}

If $\fg(\cD)$ has finite length and $K_{\fg(\cD)}|_{\fh_\cD}$ is non-degenerate, but different from $K_\cD$, then this restriction defines a strongly semisimple datum $\cD'$ with the same $\varepsilon$ and $J$, and $\fg(\cD')\cong\fg(\cD)$ by \cite{SC}*{Remark 7.9}. Requiring equality makes the labels of a strongly semisimple datum intrinsic.

By \Cref{lem:anchored}, the root spaces of a datum of finite type satisfying \Cref{thm:SC}\ref{it:SC-simple} are of the form $\fg(\cD)_\beta\cong M(\beta,\varepsilon_\beta,J_\beta)$.

\begin{theorem}\label{thm:data}
\begin{enumerate}[leftmargin=*,label=\rm{(\alph*)}]
\item\label{it:data-a} If $\cD$ is a strongly semisimple datum, then $\fg(\cD)$ is strongly semisimple and $\fh_\cD$ is a split Cartan subalgebra.
\item\label{it:data-b} Every strongly semisimple Lie algebra in $\Ver5$ is isomorphic to $\ff^{\,k}\times\fg(\cD)$ for a unique $k\geq0$ and a strongly semisimple datum $\cD$. More precisely, in the setting of \Cref{thm:SC}\ref{it:SC-recognition}, the factors $\ff_u$ acting trivially on $\ttV$ are ideals of $\fg$, and their orthogonal complement is $\fg(\cD)$, where $\cD$ is given by $\fg_{\alpha_i}\cong M(\alpha_i,\varepsilon_i,J_i)$, by the Gram matrix $G$ of the form on $\ft^*$ dual to $K_\fg|_\ft$, and by $K_\fg|_{\ff_u}=a_u^{-1}K_\ff$.
\item\label{it:data-c} A datum $\cD$ of finite type with $G$ invertible whose root spaces are simple is strongly semisimple if and only if
\begin{align}\label{eq:trace}
 G^{-1}&=2\sum_{\beta\in\varDelta^\cD_+}(-1)^{\varepsilon_\beta}3^{|J_\beta|}\,\beta\beta^{t}, &
 a_u^{-1}&=1+2\sum_{\beta\in\varDelta^\cD_+:\ u\in J_\beta}(-1)^{\varepsilon_\beta}3^{|J_\beta|-1}\qquad(u\in U),
\end{align}
where $\beta$ is written as a column in the basis $\alpha_1,\dots,\alpha_r$. In particular the entries of $G$ and $a$ of a strongly semisimple datum lie in $\F$.
\end{enumerate}
\end{theorem}
\begin{proof}
\ref{it:data-a} is the converse part of \Cref{thm:SC}, since $(\fh_\cD)_{\cl}=\ft$ is central.

\ref{it:data-b} By \Cref{thm:SC}\ref{it:SC-recognition} and \Cref{lem:anchored}, $\fg\cong\fg(\ttV,K_\fg|_\fh)$ with $\ttV_i\cong M(\alpha_i,\varepsilon_i,J_i)$, and the $\alpha_i$ form a basis of $\ft^*=Q\otimes\Bbbk$. If $\ff_u$ acts trivially on $\ttV$, it commutes with $\ttV$, $\ttV^*$ and the other summands of $\fh$, hence it is an ideal, and $\fg$ is the product of $\ff_u$ and its orthogonal complement. Removing these factors we obtain a strongly semisimple datum. The simple ideals of $\fg(\cD)$ have positive rank, so $k$ is the number of simple ideals of rank zero.

\ref{it:data-c} Let $\fg=\fg(\cD)$. The form $K_\fg|_{\fh_\cD}$ is the orthogonal sum of its restrictions to $\ft$ and to the $\ff_u$, since there are no non-zero invariant pairings between different summands. For $t,t'\in\ft$,
\[
 K_\fg(t,t')=\sum_{\beta\in\varDelta^\cD}\dim(\fg_\beta)\,\beta(t)\beta(t'),
\]
which is the first identity, because $K_\cD|_\ft$ has matrix $G^{-1}$ in the basis of $\ft$ dual to $\alpha_1,\dots,\alpha_r$. On $\ff_u$, the trace form of $X$ is $K_\ff$, so the trace form of $M(\beta,\varepsilon,J)$ is $(-1)^{\varepsilon}3^{|J|-1}K_\ff$ if $u\in J$ and zero otherwise, while $\ff_u\subset\fh$ contributes $K_\ff$.
\end{proof}

\begin{definition}\label{def:diagram}
The \emph{Dynkin diagram} of a Cartan datum $\cD$ all of whose root strings are finite is the labelled graph described in the introduction: circles $1,\dots,r$ with labels $g_{ii}$ and glyphs determined by $\varepsilon_i$ and by whether $2\alpha_i\in\varDelta^\cD$; squares $u\in U$ with labels $a_u$, joined to the circles $i$ with $u\in J_i$; bonds with labels $g_{ij}$, drawn from the Cartan integers $c_{ij}$ of \Cref{sec:strings}.
\end{definition}

The glyphs and the shapes of the bonds are redundant, since they are functions of the labels by \Cref{prop:recursion}, but they make the root system visible. A bond joins $i$ and $j$ exactly when $g_{ij}\neq0$ or $J_i\cap J_j\neq\emptyset$ (\Cref{cor:first-step}), so circles that share a square are joined. We say that $\cD$ is \emph{connected} if its diagram is.

\begin{example}
In \Cref{fig:rank-one}, the diagram of $\fsl_2$ is a white circle with label $(\alpha,\alpha)=3=\tfrac12$, the value for the Killing form $4\tr$. For $\fsl(\one\oplus X)$ the Cartan subalgebra is $\Bbbk\oplus\ff$, with $\ff=\fsl(X)$ acting on the root space $\fg_\alpha=\one\otimes X^*\cong X$; there is one square, and the Killing form is $3K_\ff$ on $\ff$, so $a=2$. For $\fv_{1,1}$ the root space is $X\otimes X=\one\oplus X$ as an object, a simple module over $\fh=\Bbbk\oplus\ff\oplus\ff$, and the double circle records that $2\alpha$ is a root.
\end{example}

\section{Root strings}\label{sec:strings}

Throughout this section $\cD=(\varepsilon,J,G,a)$ is a Cartan datum, $\fh=\fh_\cD$ and $\fg=\fg(\cD)$. Thus $\fg=\fn_-\oplus\fh\oplus\fn_+$, with $\fn_+$ generated by $\ttV=\bigoplus_i\ttV_i$ and $\fn_-$ by $\ttV^*$, and $[x,f]=\mathtt d(x\otimes f)$ for $x\in\ttV$, $f\in\ttV^*$, where $\mathtt d\colon\ttV\otimes\ttV^*\to\fh$ is characterized by $K_\cD(h,\mathtt d(x\otimes f))=\langle f,h\cdot x\rangle$; see \cite{ACEOPS}*{\S7.1}.

\subsection{Two scalars}
Let $M=M(\mu,\varepsilon,J)$ and $N=M(\nu,\eta,K)$, and let $T_I$, $I\subseteq J\cap K$, be the summands of $M\otimes N$ in \eqref{eq:fusion}. Put
\begin{equation}\label{eq:omega}
 \omega_{T_I}(M,N)\coloneqq(\mu,\nu)-\sum_{u\in J\cap K}a_u+3\sum_{u\in I}a_u .
\end{equation}

\begin{lemma}\label{lem:casimir}
The Casimir tensor $\Omega\in\fh\otimes\fh$ of the form $K_\cD$ acts on the summand $T$ of $M\otimes N$ by the scalar $\omega_T(M,N)$.
\end{lemma}
\begin{proof}
We have $\Omega=\Omega_\ft+\sum_ua_u\Omega_u$, where $\Omega_u$ is the Casimir tensor of $K_\ff$ on $\ff_u$. The first term acts by $(\mu,\nu)$. The Casimir element of $K_\ff$ acts on the adjoint module $X$ by $1$, so $\Omega_u$ acts on $X\otimes X=\one\oplus X$ by $\tfrac12(0-1-1)=-1$ on $\one$ and by $\tfrac12(1-1-1)=2$ on $X$.
\end{proof}

Let $E=M(\lambda,\varepsilon,J)$ and let $W$, $P$, $T$ be simple anchored modules such that $P$ is a summand of $E\otimes W$ and $T$ is a summand of $E\otimes P$. For $u\in J$ let $(w,p,t)\in\{0,1\}^3$ record whether $u$ belongs to the index sets of $W$, $P$, $T$, and put
\begin{equation}\label{eq:crossing}
 q(E;W,P,T)\coloneqq(-1)^{\varepsilon}\prod_{u\in J}q_u,\qquad
 q_u=\begin{cases}
 \phantom{-}1,&(w,p,t)=(0,1,0),\\
 -1,&(w,p,t)=(0,1,1),\\
 \phantom{-}2,&(w,p,t)=(1,0,1),\\
 -1,&(w,p,t)=(1,1,0),\\
 \phantom{-}3,&(w,p,t)=(1,1,1).
 \end{cases}
\end{equation}
The other three triples do not occur.

\begin{lemma}\label{lem:crossing}
Let $\iota\colon P\to E\otimes W$ and $\pi\colon E\otimes W\to P$ be morphisms of $\fh$-modules with $\pi\iota=\id_P$. Then the endomorphism $(\id_E\otimes\pi)(c_{E,E}\otimes\id_W)(\id_E\otimes\iota)$ of $E\otimes P$ acts on $T$ by the scalar $q(E;W,P,T)$.
\end{lemma}
\begin{proof}
The endomorphism is a tensor product over the factor $\Pi^{\varepsilon}$, which contributes the sign $(-1)^{\varepsilon}$, and the factors $u\in J$. For such $u$ we have to compute the diagonal coefficient, at the intermediate object $P_u\subseteq X\otimes W_u$, of the transposition $c_{X,X}\otimes\id$ acting on $\Hom(T_u,X\otimes X\otimes W_u)$. Recall that $c_{X,X}$ is $1$ on $\one=S^2X$ and $-1$ on $X=\Lambda^2X$. If $W_u=\one$ we get $1$ for $T_u=\one$ and $-1$ for $T_u=X$. If $W_u=X$ and $T_u=\one$, the space $\Hom(\one,X^{\otimes3})$ is a line contained in $\Hom(\one,\Lambda^2X\otimes X)$, and we get $-1$. If $W_u=T_u=X$, the space is two-dimensional and the transposition has eigenvalues $1$ and $-1$ on it; its coefficient at $P_u=\one$ is $1/\dim X=2$, so its coefficient at $P_u=X$ is $-2=3$.
\end{proof}

\subsection{The recursion}
Fix a vertex $i$. For $j\neq i$ the \emph{string} of $\alpha_j$ through $\alpha_i$ consists of the modules $P_n=\fg_{\alpha_j+n\alpha_i}$, $n\geq0$, and the \emph{ray} of $\alpha_i$ of the modules $P_n=\fg_{n\alpha_i}$, $n\geq1$. In both cases $P_n$ is the image of the bracket $\ttV_i\otimes P_{n-1}\to\fg$ \cite{ACEOPS}*{Lemma 7.14}.

\begin{proposition}\label{prop:recursion}
\begin{enumerate}[leftmargin=*,label=\rm{(\alph*)}]
\item\label{it:rec-string} Let $j\neq i$ and $P_n=\fg_{\alpha_j+n\alpha_i}$. Let $n\geq1$ and assume that $P_0,\dots,P_{n-1}$ are simple. Then
\[
 P_n\cong\bigoplus_{T:\ s_n(T)\neq0}T ,
\]
where $T$ runs over the simple summands of $\ttV_i\otimes P_{n-1}$ and
\begin{align}\label{eq:recursion}
 s_1(T)&=-\omega_T(\ttV_i,\ttV_j), &
 s_n(T)&=-\omega_T(\ttV_i,P_{n-1})+s_{n-1}(P_{n-1})\,q(\ttV_i;P_{n-2},P_{n-1},T)\quad(n\geq2).
\end{align}
\item\label{it:rec-ray} Let $P_n=\fg_{n\alpha_i}$. Then $P_2$ is the sum of the summands $T=T_I$ of $\ttV_i\otimes\ttV_i$ with $\varepsilon_i+|I|$ odd and $s_2(T)\coloneqq-2\,\omega_T(\ttV_i,\ttV_i)\neq0$. If $n\geq3$ and $P_2,\dots,P_{n-1}$ are simple, then $P_n$ is given by the formulas of \ref{it:rec-string}.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $b_n\colon\ttV_i\otimes P_{n-1}\to P_n$ be the bracket, and let $l_n\colon P_n\to\ttV_i\otimes P_{n-1}$ be the morphism corresponding to the bracket $\ttV_i^*\otimes P_n\to P_{n-1}$. Both are morphisms of $\fh$-modules, and $b_n$ is surjective. The kernel $Z$ of $l_n$ is zero. For rays, $Z$ commutes with $\ttV^*$, so this is \cite{ACEOPS}*{Theorem 7.1(b)}. For strings, $\bigoplus_{m\geq0}(\ad\ttV_i)^mZ$ is a graded submodule of $\bigoplus_mP_m$ over the subalgebra generated by $\fh$, $\ttV_i$, $\ttV_i^*$, and it does not meet $P_0$; such a submodule is zero by the proof of \cite{ACEOPS}*{Lemma 7.14(b)}. Hence $P_n\cong\operatorname{im}(l_nb_n)$, and since $\ttV_i\otimes P_{n-1}$ is multiplicity free when $P_{n-1}$ is simple, it remains to compute the scalar by which $l_nb_n$ acts on each summand.

For $x\in\ttV_i$, $y\in P_{n-1}$ and $f\in\ttV_i^*$, the Jacobi identity gives
\[
 [f,[x,y]]=[[f,x],y]+[x,[f,y]] ,
\]
with the sign rule for the second term. By the characterization of $\mathtt d$, the first term contributes $-\Omega$ to $l_nb_n$, which is $-\omega_T(\ttV_i,P_{n-1})$ on $T$ by \Cref{lem:casimir}. For strings with $n=1$ the second term vanishes, as $[\ttV_i^*,\ttV_j]=0$. In general the second term contributes $(\id\otimes b_{n-1})(c\otimes\id)(\id\otimes l_{n-1})$. If $P_{n-1}$ is simple, then $b_{n-1}=\lambda\pi$ and $l_{n-1}=\mu\iota$ with $\pi\iota=\id$ and $\lambda\mu=s_{n-1}(P_{n-1})$, and \Cref{lem:crossing} gives \eqref{eq:recursion}. For rays with $n=2$, both $x$ and $y$ lie in $\ttV_i$ and the second term is $\Omega\,c$, so $l_2b_2=-\Omega(1-c)$. This vanishes on the symmetric summands and equals $-2\Omega$ on the alternating ones, which are the $T_I$ with $\varepsilon_i+|I|$ odd.
\end{proof}

Hence, as long as the modules found are simple, strings and rays are computed from the labels of the diagram. If one of them is not simple, then $\cD$ is not strongly semisimple, by \Cref{thm:SC}\ref{it:SC-simple}.

\begin{definition}
The \emph{Cartan integers} of $\cD$ are $c_{ii}=2$ and $c_{ij}=-\sup\{n:\alpha_j+n\alpha_i\in\varDelta^\cD\}$ for $i\neq j$.
\end{definition}

\begin{corollary}\label{cor:first-step}
For $i\neq j$, $\alpha_i+\alpha_j$ is a root if and only if $g_{ij}\neq0$ or $J_i\cap J_j\neq\emptyset$. In particular $c_{ij}=0$ if and only if $c_{ji}=0$. If $\fg_{\alpha_i+\alpha_j}$ is simple, then $|J_i\cap J_j|\leq1$.
\end{corollary}
\begin{proof}
By \eqref{eq:omega} and \eqref{eq:recursion}, $s_1(T_I)=-g_{ij}+\sum_{u\in J_i\cap J_j}a_u-3\sum_{u\in I}a_u$. If $J_i\cap J_j=\emptyset$ there is one summand, with $s_1=-g_{ij}$. Otherwise $s_1(T_I)-s_1(T_{I\cup\{u\}})=3a_u\neq0$ for $u\in J_i\cap J_j$, $u\notin I$. So one of $s_1(T_\emptyset)$, $s_1(T_{\{u\}})$ is non-zero, and if $v\neq u$ is a second common square, so is one of $s_1(T_{\{v\}})$, $s_1(T_{\{u,v\}})$.
\end{proof}

\begin{example}\label{ex:classical-vertices}
\begin{enumerate}[leftmargin=*,label=\rm{(\roman*)}]
\item Let $\varepsilon_i=0$ and $J_i=\emptyset$. Then $q=1$, each $\ttV_i\otimes P_{n-1}$ is simple, and $s_n=-n\,g_{ij}-\binom n2g_{ii}$. So $-c_{ij}$ is the least $n\geq0$ with $(n+1)(2g_{ij}+n\,g_{ii})=0$ in $\Bbbk$; this is the Serre relation, and $-c_{ij}\leq4$ in characteristic $5$. The ray is $\{\alpha_i\}$.
\item Let $\varepsilon_i=1$ and $J_i=\emptyset$. Then $q=-1$, $s_1=-g_{ij}$ and $s_2=-g_{ii}$, and $2\alpha_i$ is a root exactly when $g_{ii}\neq0$, as for Lie superalgebras.
\item Let $\varepsilon_i=0$ and $J_i=\{u\}$. The only alternating summand of $\ttV_i\otimes\ttV_i$ is $X_{\{u\}}$, with $s_2=-2(g_{ii}+2a_u)$. For $\fsl(\one\oplus X)$ we have $g_{ii}=1$, $a_u=2$ and $2\alpha_i$ is not a root. For $g_{ii}=2$, $a_u=1$ it is a root, with root space $X$.
\end{enumerate}
\end{example}

\subsection{Rank one}
A \emph{vertex} is a datum of rank one, $(\varepsilon,J,\lambda,a)$ with $\lambda=g_{11}$; here we allow $\lambda=0$. Vertices are the possible neighbourhoods of a circle in a diagram, and by \Cref{prop:recursion}\ref{it:rec-ray} the ray of $\alpha_i$ in any datum depends only on the vertex $(\varepsilon_i,J_i,g_{ii},(a_u)_{u\in J_i})$.

\begin{proposition}\label{prop:rank-one}
Let $(\varepsilon,J,\lambda,a)$ be a vertex whose ray consists of simple modules $P_1,\dots,P_N$ with $N\leq4$, as is the case for every vertex of a strongly semisimple datum. Then $|J|\leq3$. If moreover $\lambda\in\F$ and $a_u\in\F^\times$, then, up to a permutation of $J$ and multiplication of $(\lambda,a)$ by an element of $\F^\times$, the vertex is one of the $19$ of \Cref{tab:vertices}. Exactly $13$ of these, with the labels shown in the table, are strongly semisimple data; they are the algebras of \Cref{fig:rank-one}.
\end{proposition}

\begin{proof}
For the vertices of a strongly semisimple datum the hypothesis holds by \Cref{thm:SC}\ref{it:SC-simple} and \ref{it:SC-mod5}, since $5\alpha\in5Q$. By \Cref{prop:recursion}\ref{it:rec-ray}, $P_2$ is simple or zero if and only if $\lambda-a(J)+3a(I)=0$ for all but at most one $I\subseteq J$ with $\varepsilon+|I|$ odd, where $a(I)=\sum_{u\in I}a_u$. Put $\kappa=(a(J)-\lambda)/3$ and suppose $|J|\geq4$.

If $\varepsilon=0$, at least three singletons satisfy $a_u=\kappa$, say $u=1,2,3$, and then $a(\{1,2,3\})=3\kappa\neq\kappa$. So all singletons satisfy $a_u=\kappa$, and $a(\{1,2,4\})=3\kappa\neq\kappa$ is a second exception.

If $\varepsilon=1$ and $\kappa\neq0$, then $I=\emptyset$ is the exception, so $a_u+a_v=\kappa$ for all $u\neq v$. Hence $a_u=\kappa/2$ for all $u$, and $a(\{1,2,3,4\})=2\kappa\neq\kappa$. If $\varepsilon=1$ and $\kappa=0$, then $a_u+a_v=0$ for all pairs but at most one; but three pairwise relations $a_1+a_2=a_1+a_3=a_2+a_3=0$ force $a_1=0$, so each of the four triples in $\{1,2,3,4\}$ contains an exceptional pair, and one pair lies in only two triples.

Let now $|J|\leq3$, and write $P_n=M(n\alpha,n\varepsilon,I_n)$, so that $I_1=J$. By \eqref{eq:fusion}, \eqref{eq:omega} and \eqref{eq:recursion}, the summands of $\ttV\otimes P_{n-1}$ are the $T_I$ with $I\subseteq I_{n-1}$, with index set $(J\setminus I_{n-1})\cup I$, and
\begin{equation}\label{eq:ray-step}
 s_2(T_I)=\kappa-a(I),\qquad s_n(T_I)=-(n-1)\lambda+a(I_{n-1})-3a(I)+s_{n-1}(P_{n-1})\,q\quad(n\geq3),
\end{equation}
where $q$ is the scalar \eqref{eq:crossing} for the index sets $I_{n-2}$, $I_{n-1}$ and $(J\setminus I_{n-1})\cup I$. We go through the cases; $u,v,w$ denote the elements of $J$.

\emph{$\varepsilon=0$, $J=\emptyset$.} There is no alternating summand, and $P_2=0$.

\emph{$\varepsilon=0$, $J=\{u\}$.} Here $P_2=0$ if $a_u=2\lambda$. Otherwise $P_2=X_u$ with $s_2=a_u-2\lambda$, and \eqref{eq:ray-step} gives $s_3=0$ on $\one$ and $s_3=a_u+2\lambda$ on $X_u$. So $P_3=0$ if $a_u=3\lambda$. Otherwise $P_3=X_u$, then $s_4=a_u+3\lambda\neq0$ and $s_5=a_u\neq0$ on $X_u$, and the ray is too long.

\emph{$\varepsilon=0$, $J=\{u,v\}$.} One of $a_u$, $a_v$ equals $\kappa=2(a_u+a_v-\lambda)$. If both do, then $a_u=a_v$, $\lambda=4a_u$ and $P_2=0$. If $a_v=\kappa\neq a_u$, then $\lambda=a_u+3a_v$, $P_2=X_u$ and $s_2=a_v-a_u$. Next $s_3=a_u+2a_v$ on $X_v$ and $s_3=0$ on $X_{uv}$, so $P_3=0$ if $a_u=3a_v$, which gives the ratios $(a_u,a_v)/\lambda=(3,1)$. Otherwise $P_3=X_v$, then $s_4=a_v-a_u\neq0$ on $X_u$ and $s_4=0$ on $X_{uv}$, so $P_4=X_u$, and $s_5=0$ on $X_v$, $s_5=a_u+a_v$ on $X_{uv}$. Hence $a_u=-a_v$, with ratios $(2,3)$ and ray $X_u,X_v,X_u$.

\emph{$\varepsilon=0$, $J=\{u,v,w\}$.} The sets $I$ are the singletons and $J$. If $a_u=a_v=a_w=\kappa$, then $\lambda=0$, $P_2=X_{uvw}$ with $s_2=-2\kappa$, and $s_3=-\kappa\neq0$ on the three summands $X_u$, $X_v$, $X_w$. So $J$ and two singletons satisfy $a(I)=\kappa$, say $a_u=a_v=\kappa$ and $a_w=-\kappa$; then $\lambda=3\kappa$, the ratios are $(2,2,3)$, $P_2=X_w$ with $s_2=2\kappa$, and $s_3=0$ on both summands $X_{uv}$, $X_{uvw}$.

\emph{$\varepsilon=1$, $J=\emptyset$.} Here $I=\emptyset$ and $\kappa=-2\lambda$. So $P_2=0$ if $\lambda=0$; otherwise $P_2=\one$ and $s_3=-2\lambda-s_2=0$.

\emph{$\varepsilon=1$, $J=\{u\}$.} Again $I=\emptyset$, and $P_2=0$ if $a_u=\lambda$. Otherwise $P_2=\one$ with $s_2=2(a_u-\lambda)$, and $s_3=a_u+2\lambda$ on the only summand $\Pi X_u$. So $P_3=0$ if $a_u=3\lambda$. Otherwise $s_4=0$ on $\one$ and $s_4=-a_u-\lambda$ on $X_u$, so $P_4=0$ if $a_u=4\lambda$; otherwise $s_5=a_u-\lambda\neq0$ on $\Pi X_u$.

\emph{$\varepsilon=1$, $J=\{u,v\}$.} The sets $I$ are $\emptyset$ and $J$; put $\sigma=a_u+a_v$, so that $\kappa=2(\sigma-\lambda)$. If $\kappa=\sigma=0$, then $\lambda=0$ and $P_2=0$. If $\kappa=\sigma\neq0$, then $\lambda=3\sigma$, $P_2=\one$ with $s_2=\sigma$, and $s_3=-2\lambda+s_2=0$; for labels in $\F$ the ratios are $(1,1)$ or $(3,4)$. If $\kappa=0\neq\sigma$, then $\lambda=\sigma$, $P_2=X_{uv}$ with $s_2=-\sigma$, and $s_3$ vanishes on $\Pi$ and on $\Pi X_{uv}$ and equals $3a_u+a_v$ on $\Pi X_u$ and $a_u+3a_v$ on $\Pi X_v$. These two do not vanish together, so one of them does, say $a_v=2a_u$; the ratios are $(2,4)$, $P_3=\Pi X_v$ with $s_3=2a_u$, then $P_4=X_u$ with $s_4=2a_u$, and $s_5=0$.

\emph{$\varepsilon=1$, $J=\{u,v,w\}$.} The sets $I$ are $\emptyset$ and the pairs. If $\kappa\neq0$, the three pairs satisfy $a(I)=\kappa$, so $a_u=a_v=a_w=3\kappa$ and $\lambda=\kappa$, with ratios $(3,3,3)$; then $P_2=\one$ and $s_3=-2\lambda+2s_2=0$. If $\kappa=0$, two pairs have sum zero, say $a_v=a_w=-a_u$, and $\lambda=a_v$; the ratios are $(4,1,1)$, $P_2=X_{vw}$ with $s_2=-2a_v$, then $P_3=\Pi X_u$ with $s_3=-a_v$, and $s_4=0$ on both summands.

This gives the $19$ vertices of the table. For a vertex with $\lambda\neq0$, the right-hand sides of \eqref{eq:trace} are determined by the ray. They agree with the ratios $a_u/\lambda$ in $13$ cases, for the labels shown, and in the other three cases the first one vanishes. The algebras are identified in \Cref{sec:classical} and \Cref{sec:folding}.
\end{proof}

{\small
\begin{longtable}{c|c|c|c|c|l}
\caption{The $19$ vertices with simple finite rays, up to rescaling. Here $X_{12}$ stands for $X_{\{1,2\}}$, with the squares numbered from left to right. The last column gives the rank one algebra when the labels shown form a strongly semisimple datum, and the multiplicities of $(\one,X,\Pi,\Pi X)$ in it.}\label{tab:vertices}\\
vertex & $\fg_\alpha$ & $(\alpha,\alpha)$ & $a_u/(\alpha,\alpha)$ & $\fg_{2\alpha},\fg_{3\alpha},\dots$ & algebra and object\\\hline
\endfirsthead
vertex & $\fg_\alpha$ & $(\alpha,\alpha)$ & $a_u/(\alpha,\alpha)$ & $\fg_{2\alpha},\fg_{3\alpha},\dots$ & algebra and object\\\hline
\endhead
$\vcenter{\vskip1.6mm\hbox{\begin{tikzpicture}[dyn]
\node[ev] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$3$};
\end{tikzpicture}}\vskip1.6mm}$ & $\one$ & $\neq0$ & -- & -- & $\fsl_2$, $(3,0,0,0)$ \\
$\vcenter{\vskip1.6mm\hbox{\begin{tikzpicture}[dyn]
\node[ev] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$0$};
\end{tikzpicture}}\vskip1.6mm}$ & $\one$ & $0$ & -- & -- &  \\
$\vcenter{\vskip1.6mm\hbox{\begin{tikzpicture}[dyn]
\draw[att] (0.000,-0.950)--(0.000,0.000);
\node[ev] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$1$};
\node[sq] at (0.000,-0.950) {$2$};
\end{tikzpicture}}\vskip1.6mm}$ & $X_{1}$ & $\neq0$ & $(2)$ & -- & $\fsl(\one\oplus X)$, $(1,3,0,0)$ \\
$\vcenter{\vskip1.6mm\hbox{\begin{tikzpicture}[dyn]
\draw[att] (0.000,-0.950)--(0.000,0.000);
\node[evd] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$2$};
\node[sq] at (0.000,-0.950) {$1$};
\end{tikzpicture}}\vskip1.6mm}$ & $X_{1}$ & $\neq0$ & $(3)$ & $X_{1}$ &  \\
$\vcenter{\vskip1.6mm\hbox{\begin{tikzpicture}[dyn]
\draw[att] (-0.210,-0.950)--(0.000,0.000);
\draw[att] (0.210,-0.950)--(0.000,0.000);
\node[ev] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$2$};
\node[sq] at (-0.210,-0.950) {$3$};
\node[sq] at (0.210,-0.950) {$3$};
\end{tikzpicture}}\vskip1.6mm}$ & $X_{12}$ & $\neq0$ & $(4,4)$ & -- & $\fsl(X\oplus X)$, $(3,4,0,0)$ \\
$\vcenter{\vskip1.6mm\hbox{\begin{tikzpicture}[dyn]
\draw[att] (-0.210,-0.950)--(0.000,0.000);
\draw[att] (0.210,-0.950)--(0.000,0.000);
\node[evd] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$3$};
\node[sq] at (-0.210,-0.950) {$3$};
\node[sq] at (0.210,-0.950) {$4$};
\end{tikzpicture}}\vskip1.6mm}$ & $X_{12}$ & $\neq0$ & $(1,3)$ & $X_{2}$ & $\fso(3X)$, $(3,6,0,0)$ \\
$\vcenter{\vskip1.6mm\hbox{\begin{tikzpicture}[dyn]
\draw[att] (-0.210,-0.950)--(0.000,0.000);
\draw[att] (0.210,-0.950)--(0.000,0.000);
\node[evd] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$3$};
\node[sq] at (-0.210,-0.950) {$4$};
\node[sq] at (0.210,-0.950) {$1$};
\end{tikzpicture}}\vskip1.6mm}$ & $X_{12}$ & $\neq0$ & $(3,2)$ & $X_{2},\ X_{1},\ X_{2}$ & $\fv_{1,1}$, $(3,10,0,0)$ \\
$\vcenter{\vskip1.6mm\hbox{\begin{tikzpicture}[dyn]
\draw[att] (-0.420,-0.950)--(0.000,0.000);
\draw[att] (0.000,-0.950)--(0.000,0.000);
\draw[att] (0.420,-0.950)--(0.000,0.000);
\node[evd] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$2$};
\node[sq] at (-0.420,-0.950) {$1$};
\node[sq] at (0.000,-0.950) {$4$};
\node[sq] at (0.420,-0.950) {$4$};
\end{tikzpicture}}\vskip1.6mm}$ & $X_{123}$ & $\neq0$ & $(3,2,2)$ & $X_{1}$ & $\fso(\one\oplus 3X)$, $(3,9,0,0)$ \\
$\vcenter{\vskip1.6mm\hbox{\begin{tikzpicture}[dyn]
\node[ob] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$1$};
\end{tikzpicture}}\vskip1.6mm}$ & $\Pi $ & $\neq0$ & -- & $\one$ & $\mathfrak{osp}(1|2)$, $(3,0,2,0)$ \\
$\vcenter{\vskip1.6mm\hbox{\begin{tikzpicture}[dyn]
\node[ox] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$0$};
\end{tikzpicture}}\vskip1.6mm}$ & $\Pi $ & $0$ & -- & -- &  \\
$\vcenter{\vskip1.6mm\hbox{\begin{tikzpicture}[dyn]
\draw[att] (0.000,-0.950)--(0.000,0.000);
\node[ox] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$4$};
\node[sq] at (0.000,-0.950) {$4$};
\end{tikzpicture}}\vskip1.6mm}$ & $\Pi X_{1}$ & $\neq0$ & $(1)$ & -- & $\fsl(\one\oplus\Pi X)$, $(1,1,0,2)$ \\
$\vcenter{\vskip1.6mm\hbox{\begin{tikzpicture}[dyn]
\draw[att] (0.000,-0.950)--(0.000,0.000);
\node[ob] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$3$};
\node[sq] at (0.000,-0.950) {$4$};
\end{tikzpicture}}\vskip1.6mm}$ & $\Pi X_{1}$ & $\neq0$ & $(3)$ & $\one$ & $\fso(\one\oplus 2\Pi X)$, $(3,1,0,2)$ \\
$\vcenter{\vskip1.6mm\hbox{\begin{tikzpicture}[dyn]
\draw[att] (0.000,-0.950)--(0.000,0.000);
\node[ob] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$2$};
\node[sq] at (0.000,-0.950) {$3$};
\end{tikzpicture}}\vskip1.6mm}$ & $\Pi X_{1}$ & $\neq0$ & $(4)$ & $\one,\ \Pi X_{1}$ & $\fv_{1,2}$, $(3,1,0,4)$ \\
$\vcenter{\vskip1.6mm\hbox{\begin{tikzpicture}[dyn]
\draw[att] (-0.210,-0.950)--(0.000,0.000);
\draw[att] (0.210,-0.950)--(0.000,0.000);
\node[ob] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$1$};
\node[sq] at (-0.210,-0.950) {$1$};
\node[sq] at (0.210,-0.950) {$1$};
\end{tikzpicture}}\vskip1.6mm}$ & $\Pi X_{12}$ & $\neq0$ & $(1,1)$ & $\one$ &  \\
$\vcenter{\vskip1.6mm\hbox{\begin{tikzpicture}[dyn]
\draw[att] (-0.210,-0.950)--(0.000,0.000);
\draw[att] (0.210,-0.950)--(0.000,0.000);
\node[ob] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$4$};
\node[sq] at (-0.210,-0.950) {$2$};
\node[sq] at (0.210,-0.950) {$1$};
\end{tikzpicture}}\vskip1.6mm}$ & $\Pi X_{12}$ & $\neq0$ & $(3,4)$ & $\one$ &  \\
$\vcenter{\vskip1.6mm\hbox{\begin{tikzpicture}[dyn]
\draw[att] (-0.210,-0.950)--(0.000,0.000);
\draw[att] (0.210,-0.950)--(0.000,0.000);
\node[ob] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$1$};
\node[sq] at (-0.210,-0.950) {$2$};
\node[sq] at (0.210,-0.950) {$4$};
\end{tikzpicture}}\vskip1.6mm}$ & $\Pi X_{12}$ & $\neq0$ & $(2,4)$ & $X_{12},\ \Pi X_{2},\ X_{1}$ & $\fv_{1,3}$, $(3,6,2,4)$ \\
$\vcenter{\vskip1.6mm\hbox{\begin{tikzpicture}[dyn]
\draw[att] (-0.210,-0.950)--(0.000,0.000);
\draw[att] (0.210,-0.950)--(0.000,0.000);
\node[ox] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$0$};
\node[sq] at (-0.210,-0.950) {$1$};
\node[sq] at (0.210,-0.950) {$4$};
\end{tikzpicture}}\vskip1.6mm}$ & $\Pi X_{12}$ & $0$ & $a_1+a_2=0$ & -- &  \\
$\vcenter{\vskip1.6mm\hbox{\begin{tikzpicture}[dyn]
\draw[att] (-0.420,-0.950)--(0.000,0.000);
\draw[att] (0.000,-0.950)--(0.000,0.000);
\draw[att] (0.420,-0.950)--(0.000,0.000);
\node[ob] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$4$};
\node[sq] at (-0.420,-0.950) {$2$};
\node[sq] at (0.000,-0.950) {$2$};
\node[sq] at (0.420,-0.950) {$2$};
\end{tikzpicture}}\vskip1.6mm}$ & $\Pi X_{123}$ & $\neq0$ & $(3,3,3)$ & $\one$ & $\fso(\one\oplus X\oplus 2\Pi X)$, $(3,3,2,4)$ \\
$\vcenter{\vskip1.6mm\hbox{\begin{tikzpicture}[dyn]
\draw[att] (-0.420,-0.950)--(0.000,0.000);
\draw[att] (0.000,-0.950)--(0.000,0.000);
\draw[att] (0.420,-0.950)--(0.000,0.000);
\node[ob] at (0.000,0.000) {};
\node[lab] at (0.000,0.360) {$4$};
\node[sq] at (-0.420,-0.950) {$1$};
\node[sq] at (0.000,-0.950) {$4$};
\node[sq] at (0.420,-0.950) {$4$};
\end{tikzpicture}}\vskip1.6mm}$ & $\Pi X_{123}$ & $\neq0$ & $(4,1,1)$ & $X_{23},\ \Pi X_{1}$ & $\fv_{1,4}$, $(3,5,2,6)$ \\
 
\end{longtable}
}

For a vertex with $\lambda\neq0$ only the ratios $a_u/\lambda$ matter for the ray. Three vertices are isotropic. Three more have $\lambda\neq0$ but are not strongly semisimple under any rescaling: for them the Killing form of $\fg(\cD)$ vanishes on $\fh$. All vertices of \Cref{tab:vertices} except the even isotropic one and those of $\fv_{1,1}$ and $\fv_{1,3}$ occur in strongly semisimple diagrams of rank two.

\subsection{The first two steps of a string}\label{sec:two-steps}
Let $i\neq j$ be vertices of a datum. We write $(\varepsilon,J,\lambda,a)$ for the vertex $i$ and put $S=J\cap J_j$, $g=g_{ij}$. By \Cref{cor:first-step} we may assume that $|S|\leq1$, and that $g\neq0$ if $S=\emptyset$. As long as the modules $P_n=\fg_{\alpha_j+n\alpha_i}$ are simple, we write their index sets as $(J_j\setminus J)\cup I_n$ with $I_n\subseteq J$; thus $I_0=S$. The summands of $\ttV_i\otimes P_{n-1}$ are the $T_I$ with $I\subseteq I_{n-1}$, the summand $T_I$ has $I_n=(J\setminus I_{n-1})\cup I$, and \eqref{eq:recursion} becomes
\begin{equation}\label{eq:bond-step}
 s_n(T_I)=-g-(n-1)\lambda+a(I_{n-1})-3a(I)+s_{n-1}(P_{n-1})\,q ,
\end{equation}
where the last term is absent for $n=1$ and $q$ is the scalar \eqref{eq:crossing} for the sets $I_{n-2}$, $I_{n-1}$, $I_n$. Hence the string of $\alpha_j$ through $\alpha_i$, and in particular $c_{ij}$, depends only on the vertex $i$ and on $(S,g)$.

As in the proof of \Cref{prop:rank-one} let $\kappa=(a(J)-\lambda)/3$, and let $R$ be the set of the $I\subseteq J$ with $\varepsilon+|I|$ odd and $a(I)\neq\kappa$, so that $\fg_{2\alpha_i}=\bigoplus_{I\in R}M(2\alpha_i,0,I)$. By that proof, for arbitrary labels, $R=\emptyset$ exactly for the even isotropic vertex and for the following vertices, for which we use the notation of \Cref{tab:vertices}:
\begin{equation}\label{eq:linear-vertices}
\begin{aligned}
 L_1&=\one, & L_3&=X_1\,(2), & L_5&=X_{12}\,(4,4),\\
 L_2&=\Pi\ (\lambda=0), & L_4&=\Pi X_1\,(1), & L_6&=\Pi X_{12}\ (\lambda=0).
\end{aligned}
\end{equation}

\begin{lemma}\label{lem:two-steps}
\begin{enumerate}[leftmargin=*,label=\rm{(\alph*)}]
\item\label{it:two-a} Let $S=\emptyset$. Then $I_1=J$, $s_1=-g$, and for $I\subseteq J$
\[
 s_2(T_I)=\begin{cases}3(\kappa-a(I)),&\varepsilon+|I|\text{ odd},\\ 3(\kappa+g-a(I)),&\varepsilon+|I|\text{ even}.\end{cases}
\]
\item\label{it:two-b} Let $S=\{u\}$. Then $P_1$ is simple if and only if $g=3a_u$ or $g=a_u$. If $g=3a_u$, then $I_1=J\setminus\{u\}$, $s_1=3a_u$, and
\[
 s_2(T_I)=3(\kappa-a(I^+))\qquad(I\subseteq J\setminus\{u\}),
\]
where $I^+$ is the one of the sets $I$, $I\cup\{u\}$ with $\varepsilon+|I^+|$ odd. If $g=a_u$, then $I_1=J$, $s_1=2a_u$, and for $I\subseteq J$
\[
 s_2(T_I)=\begin{cases}3(\kappa-a(I)),&u\in I,\ \varepsilon+|I|\text{ odd},\\ 3(\kappa-a(I\triangle\{u\})),&\varepsilon+|I|\text{ even},\\ 3(\kappa+2a_u-a(I)),&u\notin I,\ \varepsilon+|I|\text{ odd}.\end{cases}
\]
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{it:two-a} The module $\ttV_i\otimes\ttV_j$ is simple. For $n=2$ each $u\in J$ contributes to $q$ the factor $1$ if $u\notin I$ and $-1$ if $u\in I$, so \eqref{eq:bond-step} gives $s_2(T_I)=-g-\lambda+a(J)-3a(I)-(-1)^{\varepsilon+|I|}g$, and $a(J)-\lambda=3\kappa$.

\ref{it:two-b} By \eqref{eq:bond-step}, $s_1=-g+a_u$ on the summand with $I_1=J\setminus\{u\}$ and $s_1=-g-2a_u$ on the summand with $I_1=J$. If $g=3a_u$, the factor of $q$ at $u$ is $2$ and the other factors are as before, so
\[
 s_2(T_I)=-3a_u-\lambda+a(J\setminus\{u\})-3a(I)+6a_u(-1)^{\varepsilon+|I|}=3\kappa-3a(I)+a_u\bigl(1+(-1)^{\varepsilon+|I|}\bigr).
\]
If $g=a_u$, the factor at $u$ is $-1$ for $u\notin I$ and $3$ for $u\in I$, and $s_2(T_I)=3\kappa-a_u-3a(I)+2a_uq$ with $q=-(-1)^{\varepsilon+|I|}$, resp.\ $q=2(-1)^{\varepsilon+|I|}$.
\end{proof}

Thus a string begins like the ray of $\alpha_i$: for $S=\emptyset$, and for $S=\{u\}$ with $g=3a_u$, the summands of $P_2$ contain a copy of the summands of $\fg_{2\alpha_i}$.

\begin{proposition}\label{prop:linear}
The module $\fg_{\alpha_i+\alpha_j}$ is simple and $c_{ij}=-1$ if and only if the vertex $i$ and $(S,g)$ are as follows:
\begin{center}
\begin{tabular}{l|l|l}
vertex $i$ & labels & $(S,g)$\\\hline
$L_1$: $\varepsilon=0$, $J=\emptyset$ & $\lambda\neq0$ & $(\emptyset,2\lambda)$\\
$L_2$: $\varepsilon=1$, $J=\emptyset$ & $\lambda=0$ & $(\emptyset,g)$, $g\neq0$\\
$L_3$: $\varepsilon=0$, $J=\{u\}$ & $\lambda=3a_u$ & $(\emptyset,-a_u)$, $(\{u\},3a_u)$, $(\{u\},a_u)$\\
$L_4$: $\varepsilon=1$, $J=\{u\}$ & $\lambda=a_u$ & $(\emptyset,a_u)$, $(\{u\},3a_u)$\\
$L_5$: $\varepsilon=0$, $J=\{u,v\}$ & $a_u=a_v$, $\lambda=4a_u$ & $(\{u\},3a_u)$, $(\{v\},3a_v)$\\
$L_6$: $\varepsilon=1$, $J=\{u,v\}$ & $a_u+a_v=0$, $\lambda=0$ & $(\{u\},3a_u)$, $(\{v\},3a_v)$
\end{tabular}
\end{center}
\end{proposition}
\begin{proof}
We need $P_1$ simple and $P_2=0$, and we use \Cref{lem:two-steps}. If $S=\{u\}$ and $g=3a_u$, the map $I\mapsto I^+$ is a bijection onto the sets $I'\subseteq J$ with $\varepsilon+|I'|$ odd, so $P_2=0$ if and only if $R=\emptyset$; this gives the vertices \eqref{eq:linear-vertices} that have squares. If $S=\emptyset$, then $P_2=0$ if and only if $R=\emptyset$ and $a(I)=\kappa+g$ for all $I$ with $\varepsilon+|I|$ even. For $\varepsilon=0$, $J=\emptyset$ the set $I=\emptyset$ gives $g=-\kappa=2\lambda$, so $\lambda\neq0$, and for $L_2$ there is no such $I$. For $L_3$ we have $\kappa=a_u$, and $I=\emptyset$ gives $g=-a_u$. For $L_4$ we have $\kappa=0$, and $I=\{u\}$ gives $g=a_u$. For $L_5$ the sets $\emptyset$ and $J$ give $g=-\kappa$ and $g=2a_u-\kappa$, and for $L_6$ the two singletons give $g=a_u$ and $g=a_v=-a_u$; both are impossible. If $S=\{u\}$ and $g=a_u$, every element of $R$ gives a non-zero summand, so $R=\emptyset$, and moreover $a(I)=\kappa+2a_u$ for all $I\subseteq J\setminus\{u\}$ with $\varepsilon+|I|$ odd. For $L_3$ there is no such $I$. For $L_4$ and $L_6$ the set $I=\emptyset$ gives $\kappa+2a_u=2a_u\neq0$, and for $L_5$ the set $I=\{v\}$ gives $a_v\neq\kappa+2a_u=3a_u$.
\end{proof}

By \Cref{def:word-data} below, $L_1,\dots,L_6$ are the vertices $Y_1\otimes Y_2^*$ of the data $\cD^\tau_{\fsl}(Y_1,Y_2)$, and the pairs $(S,g)$ of the table are those of two adjacent vertices of $\cD^\tau_{\fsl}(Y_1,Y_2,Y_3)$, except for $(\{u\},a_u)$ at $L_3$, which occurs at the last vertex of $\cD^\tau_{\fso}(0;Y_1,X)$.

\section{The Weyl groupoid of a diagram}\label{sec:groupoid}

\subsection{Reflections}
Let $\cD$ be a Cartan datum and let $i$ be a vertex such that $c_{ij}>-\infty$ for all $j$. By \cite{ACEOPS}*{Lemma 7.14}, the top $\fg_{\alpha_j-c_{ij}\alpha_i}$ of each string through $\alpha_i$ is a simple $\fh$-module. Let $s_i\in\operatorname{GL}(Q)$ be given by $s_i(\alpha_j)=\alpha_j-c_{ij}\alpha_i$, and let $S_i$ be its matrix.

\begin{definition}\label{def:reflection}
The \emph{reflection} of $\cD$ at $i$ is $r_i(\cD)=(\varepsilon',J',G',a)$, where $(\varepsilon'_i,J'_i)=(\varepsilon_i,J_i)$, the pair $(\varepsilon'_j,J'_j)$ for $j\neq i$ is defined by $\fg_{\alpha_j-c_{ij}\alpha_i}\cong M(\alpha_j-c_{ij}\alpha_i,\varepsilon'_j,J'_j)$, and $G'=S_i^{t}GS_i$.
\end{definition}

In terms of diagrams: the circles and the squares stay in place and the squares keep their labels; the circle $j\neq i$ acquires the squares and the parity of the top of its string, which \Cref{prop:recursion} computes; the labels on circles and bonds are transformed by $S_i$; then glyphs and bonds are redrawn.

\begin{proposition}[\cite{ACEOPS}*{\S7.4}]\label{prop:reflection}
The reflection $r_i(\cD)$ is a Cartan datum with the same realization $(\fh_\cD,K_\cD)$, and there is an isomorphism $\fg(r_i(\cD))\cong\fg(\cD)$ which is the identity on $\fh_\cD$ and maps $\fg(r_i(\cD))_\beta$ onto $\fg(\cD)_{s_i(\beta)}$. Moreover $r_i(\cD)$ has the same Cartan integers $c_{ij}$, $j\neq i$, and $r_i(r_i(\cD))=\cD$. If $\cD$ is strongly semisimple, so is $r_i(\cD)$.
\end{proposition}
\begin{proof}
This is \cite{ACEOPS}*{Theorem 7.17} and its corollary for the presentation of $\fg(\cD)$ by the modules $\ttV_i^*$ and $\fg_{\alpha_j-c_{ij}\alpha_i}$, $j\neq i$, over $(\fh_\cD,K_\cD)$; their weights are the $s_i(\alpha_j)$, whose Gram matrix is $S_i^tGS_i$, and $\ttV_i^*\cong M(-\alpha_i,\varepsilon_i,J_i)$. Every $\ff_u$ acts non-trivially on one of the new generators, because these generate $\fg(\cD)$ together with $\fh_\cD$. The last assertion holds because $K_{\fg(\cD)}|_{\fh_\cD}$ is not changed.
% CHECK: numbering of [ACEOPS, Section 7] against the arXiv version.
\end{proof}

A datum is \emph{regular} if all iterated reflections are defined. For a regular datum $\cD$, the \emph{Weyl groupoid} $\mathcal W(\cD)$ has as objects the data obtained from $\cD$ by reflections, and its morphisms are generated by $s_i\colon\cD'\to r_i(\cD')$. The \emph{real roots} of $\cD$ are the elements $w(\alpha_i)\in Q$ for $w\colon\cD'\to\cD$ in $\mathcal W(\cD)$. By \cite{ACEOPS}*{Theorem 7.23}, the Cartan matrices $(c_{ij})$ of the objects form a Cartan graph in the sense of \cites{HY,HS}, and the sets $\varDelta^{\cD'}$ a root system over it; in particular $w(\varDelta^{\cD'})=\varDelta^{\cD}$ for $w\colon\cD'\to\cD$.

\begin{theorem}\label{thm:finite-type}
For a Cartan datum $\cD$, the following are equivalent.
\begin{enumerate}[leftmargin=*,label=\rm{(\roman*)}]
\item $\cD$ is of finite type.
\item $\cD$ is regular, it has finitely many real roots, and the ray of each vertex of each object of $\mathcal W(\cD)$ is finite and consists of finite modules.
\end{enumerate}
In this case every root of $\cD$ is $w(n\alpha_i)$ for some $w\colon\cD'\to\cD$ in $\mathcal W(\cD)$ and some root $n\alpha_i$ of $\cD'$, and $\fg(\cD)_{w(n\alpha_i)}\cong\fg(\cD')_{n\alpha_i}$.
\end{theorem}
\begin{proof}
That (i) implies (ii) is \cite{ACEOPS}*{\S7.5}. Assume (ii). Among the morphisms $w\colon\cD\to\cD'$ choose one for which the number of positive real roots $\gamma$ of $\cD$ with $w(\gamma)$ negative is maximal. If $w^{-1}(\alpha_i)$ were positive for some simple root $\alpha_i$ of $\cD'$, then $s_iw$ would send to negative roots the same real roots as $w$ and also $w^{-1}(\alpha_i)$, because $s_i$ permutes the positive real roots other than $\alpha_i$. Hence $w^{-1}(\alpha_i)$ is negative for all $i$, so $w^{-1}$ maps positive roots to negative roots, and so does $w$.

Write $w=s_{i_\ell}\cdots s_{i_1}$, and let $\beta\in\varDelta^\cD_+$. A reflection $s_i$ changes only the coefficient of $\alpha_i$, so it maps positive roots that are not multiples of $\alpha_i$ to positive roots. As $w(\beta)$ is negative, there is a first $k$ such that $\beta_k=s_{i_{k-1}}\cdots s_{i_1}(\beta)$ is a multiple $n\alpha_{i_k}$ of the simple root $\alpha_{i_k}$ of the object $\cD_k$ reached after $k-1$ steps, and $\fg(\cD)_\beta\cong\fg(\cD_k)_{n\alpha_{i_k}}$ by \Cref{prop:reflection}. Therefore $\varDelta^\cD_+$ is finite and $\fg(\cD)$ has finite length.
\end{proof}

\subsection{Isomorphisms}

\begin{theorem}\label{thm:isomorphism}
Let $\cD$ and $\cD'$ be strongly semisimple data. Then $\fg(\cD)\cong\fg(\cD')$ if and only if $\cD'$ is, up to renumbering its vertices, an object of $\mathcal W(\cD)$. More precisely, the objects of $\mathcal W(\cD)$ are the data attached by \Cref{thm:data}\ref{it:data-b} to $\fg(\cD)$, for all split Cartan subalgebras and all bases.
\end{theorem}
\begin{proof}
One implication is \Cref{prop:reflection}. Conversely, let $\phi\colon\fg(\cD')\to\fg=\fg(\cD)$ be an isomorphism. By \Cref{thm:SC}\ref{it:SC-conjugacy} we may assume that $\phi(\fh_{\cD'})=\fh_\cD$. The torus of \cite{SC}*{Theorem 4.6} is determined by the split Cartan subalgebra, so $\phi$ identifies the lattices and the root space decompositions. Thus $\cD'$ is the datum of $\fg$ with respect to $\fh_\cD$ and a basis $B'$ of $Q$ with $\varDelta^\cD\subseteq\N B'\cup-\N B'$, and $\cD$ is the datum for $B=\{\alpha_1,\dots,\alpha_r\}$.

We argue by induction on the number $n(B,B')$ of roots that are positive for $B$ and negative for $B'$. If $n(B,B')=0$, both positive systems coincide, each of $B$, $B'$ is contained in the non-negative span of the other, and two bases of a lattice with this property are equal. Otherwise some $\alpha_i\in B$ is negative for $B'$. The roots that are positive for the basis $s_i(B)$ of $r_i(\cD)$ are the positive roots for $B$ that are not multiples of $\alpha_i$, and the negative multiples of $\alpha_i$. Hence $n(s_i(B),B')<n(B,B')$, and by \Cref{prop:reflection} the datum of $\fg$ for $s_i(B)$ is $r_i(\cD)$.
\end{proof}

\begin{proposition}\label{prop:simple}
For a strongly semisimple datum $\cD$, the Lie algebra $\fg(\cD)$ is simple if and only if $\cD$ is connected. In general $\fg(\cD)$ is the product of the algebras of the connected components of $\cD$.
\end{proposition}
\begin{proof}
If $\cD=\cD_1\sqcup\cD_2$ with no bonds between the two parts, then by \Cref{cor:first-step} the realizations and the brackets split, and $\fg(\cD)=\fg(\cD_1)\times\fg(\cD_2)$. Conversely, $\fg(\cD)$ is a product of simple ideals \cite{ACEOPS}*{Theorem 4.10}. Each simple ideal is stable under $\fh$ and under the torus of \cite{SC}*{Theorem 4.6}, which is connected, so it is the sum of its intersections with $\fh$ and with the root spaces. Hence each simple $\fh$-module $\ttV_i$ lies in one ideal, and $[\ttV_i,\ttV_j]=0$ when they lie in different ideals. If $\cD$ is connected, all $\ttV_i$ lie in one ideal, which then contains $\ttV^*$ and $\fh=[\ttV,\ttV^*]$.
\end{proof}

\subsection{Sub-data and admissibility}
For a set $S$ of vertices of $\cD$ let $\cD|_S$ be the datum obtained by keeping the vertices in $S$, the squares attached to them and the corresponding labels. By \cite{ACEOPS}*{\S7.2}, the subalgebra of $\fg(\cD)$ generated by $\fh_\cD$ and $\ttV_i$, $\ttV_i^*$, $i\in S$, is $\fh_\cD\oplus\bigoplus_{\beta\in\varDelta^\cD\cap\Z S}\fg(\cD)_\beta$, and it is the contragredient Lie algebra of $\bigoplus_{i\in S}\ttV_i$ over $(\fh_\cD,K_\cD)$. It differs from $\fg(\cD|_S)$ only in the torus, so
\begin{equation}\label{eq:sub-roots}
 \varDelta^{\cD|_S}=\varDelta^\cD\cap\Z S,\qquad \fg(\cD|_S)_\beta\cong\fg(\cD)_\beta ,
\end{equation}
and the strings, rays and reflections of $\cD|_S$ are those of $\cD$ in the directions of $S$.

\begin{definition}\label{def:admissible}
A Cartan datum $\cD=(\varepsilon,J,G,a)$ with $G\in\F^{r\times r}$ and $a_u\in\F^\times$ is \emph{admissible} if it is regular and, at every object of $\mathcal W(\cD)$,
\begin{enumerate}[leftmargin=*,label=\rm{(A\arabic*)}]
\item\label{it:A1} all modules in the strings and rays are simple;
\item\label{it:A2} no root lies in $5Q$;
\item\label{it:A3} two roots whose images in $Q/5Q$ are proportional are proportional.
\end{enumerate}
\end{definition}

\begin{proposition}\label{prop:admissible}
\begin{enumerate}[leftmargin=*,label=\rm{(\alph*)}]
\item\label{it:adm-a} If $\cD$ is strongly semisimple, then $\cD|_S$ is admissible for every $S$.
\item\label{it:adm-b} Admissibility can be decided by a finite computation: if \ref{it:A1}--\ref{it:A3} hold for the roots found so far, these lie on at most $(5^r-1)/4$ lines, with at most four positive roots on each, and strings and rays have length at most $4$.
\item\label{it:adm-c} An admissible datum is of finite type. It is strongly semisimple if and only if $G$ is invertible and \eqref{eq:trace} holds.
\item\label{it:adm-d} If $\cD$ is admissible, so is $\cD|_S$, and the real roots of $\cD|_S$ are the real roots of $\cD$ lying in $\Z S$.
\end{enumerate}
\end{proposition}
\begin{proof}
\ref{it:adm-a} For $\cD$ itself this is \Cref{thm:SC}\ref{it:SC-simple}, \ref{it:SC-mod5} and \Cref{prop:reflection}; for $\cD|_S$ it follows from \eqref{eq:sub-roots}. \ref{it:adm-b} The images of the roots in the projective space of $Q/5Q$ determine their lines by \ref{it:A3}, and the fifth multiple of a root is excluded by \ref{it:A2}; a string reaching $\alpha_j+5\alpha_i$ would contradict \ref{it:A3}. \ref{it:adm-c} is \Cref{thm:finite-type} and \Cref{thm:data}\ref{it:data-c}. \ref{it:adm-d} The first assertion follows from \eqref{eq:sub-roots}. By \Cref{thm:finite-type}, applied to $\cD$ and to $\cD|_S$, in both data the real roots are the roots $\beta$ such that $q\beta$ is not a root for $0<q<1$, and this condition is the same in $\cD$ and in $\cD|_S$.
\end{proof}

\begin{lemma}\label{lem:bases}
Let $\cD$ be an admissible datum and let $f\colon Q\to\mathbb R$ be a linear form that does not vanish on $\varDelta^\cD$. Then the roots $\beta$ of $\cD$ with $f(\beta)>0$ are the positive roots of an object of $\mathcal W(\cD)$.
\end{lemma}
\begin{proof}
By induction on the number of positive roots $\beta$ of $\cD$ with $f(\beta)<0$. If there is one, then $f(\alpha_i)<0$ for some $i$, and the positive roots of $r_i(\cD)$ are the positive roots of $\cD$ that are not multiples of $\alpha_i$, and the negative multiples of $\alpha_i$, as in the proof of \Cref{thm:isomorphism}.
\end{proof}

In an admissible datum every root space is $M(\beta,\varepsilon_\beta,J_\beta)$ with $|J_\beta|\leq3$ (\Cref{prop:rank-one}, \Cref{thm:finite-type}), and two vertices of an object share at most one square (\Cref{cor:first-step}).

By \Cref{thm:data}, \Cref{thm:isomorphism} and \Cref{prop:simple}, the simple strongly semisimple Lie algebras of rank $r\geq1$ correspond to the orbits, under reflections and renumbering, of the connected admissible data of rank $r$ with $G$ invertible that satisfy \eqref{eq:trace}; and every connected sub-diagram of such a datum is admissible.

\section{The classical algebras}\label{sec:classical}

\subsection{Word data}
A \emph{word} is a sequence $Y_1,\dots,Y_n$ of simple objects of $\Ver5$. We write $d_k=\dim Y_k\in\{1,3,-1,2\}$, $|Y_k|\in\{0,1\}$ for the parity ($|\one|=|X|=0$, $|\Pi|=|\Pi X|=1$) and $U_Y=\{k:Y_k\in\{X,\Pi X\}\}$. Fix $\tau\in\F^\times$ and put $\gamma_k=(\tau d_k)^{-1}$.

\begin{definition}\label{def:word-data}
\begin{enumerate}[leftmargin=*,label=\rm{(\alph*)}]
\item $\cD^\tau_{\fsl}(Y_1,\dots,Y_n)$, $n\geq2$, has vertices $1,\dots,n-1$ and squares $U_Y$, with
\begin{align*}
 \varepsilon_i&=|Y_i|+|Y_{i+1}|, & J_i&=\{i,i+1\}\cap U_Y, & g_{ii}&=\gamma_i+\gamma_{i+1}, & g_{i,i+1}&=-\gamma_{i+1}, & a_k&=3\gamma_k .
\end{align*}
\item $\cD^\tau_{\fso}(A;Y_1,\dots,Y_n)$, $n\geq1$, where $A\in\{0,\one,X,\one\oplus X\}$, has vertices $1,\dots,n$. The vertices $i<n$ and the squares in $U_Y$ are as in \textup{(a)}. There are $0$, $0$, $1$, $2$ further squares, forming a set $U_A$, with labels $2/\tau$ if $A=X$ and $4/\tau$ if $A=\one\oplus X$. The last vertex is:
\begin{itemize}[leftmargin=*]
\item[\rm(B)] if $A\neq0$: $\varepsilon_n=|Y_n|$, $J_n=(\{n\}\cap U_Y)\cup U_A$, $g_{nn}=\gamma_n$, $g_{n-1,n}=-\gamma_n$;
\item[\rm(C)] if $A=0$ and $Y_n\neq\one$: $\varepsilon_n=0$, $J_n=\{n\}$ if $Y_n=X$ and $J_n=\emptyset$ otherwise, $g_{nn}=4\gamma_n$, $g_{n-1,n}=-2\gamma_n$;
\item[\rm(D)] if $A=0$, $Y_n=\one$ and $n\geq2$: $\varepsilon_n=|Y_{n-1}|$, $J_n=\{n-1\}\cap U_Y$, $g_{nn}=\gamma_{n-1}+\gamma_n$, $g_{n-1,n}=\gamma_{n-1}-\gamma_n$, $g_{n-2,n}=-\gamma_{n-1}$.
\end{itemize}
\end{enumerate}
The entries of $G$ not listed are zero, and squares attached to no vertex are removed.
\end{definition}

Thus $G$ is the Gram matrix of the vectors $e_i-e_{i+1}$, $i<n$, and of $e_n$, $2e_n$ or $e_{n-1}+e_n$ in cases (B), (C), (D), for the form $(e_k,e_l)=\delta_{kl}\gamma_k$. In case (a), $G$ is invertible if and only if $\sum_kd_k\neq0$; in case (b) it is always invertible. \Cref{fig:classical} shows some examples.

\begin{figure}[ht]
\centering
\begin{tabular}{c@{\qquad}c}
\dynSlWord & \dynSoB\\
$\fsl(\one\oplus X\oplus\Pi X\oplus\Pi\oplus\one)$ & $\fso(\one\oplus H(\one\oplus X\oplus\Pi X))$\\[4mm]
\dynSoC & \dynSoD\\
$\fso(H(\one\oplus X\oplus\Pi))$ & $\fso(H(X\oplus\Pi X\oplus\one\oplus\one))$\\[4mm]
\multicolumn{2}{c}{\dynSoOneX}\\
\multicolumn{2}{c}{$\fso(\one\oplus X\oplus H(\one\oplus\Pi X\oplus X))$}
\end{tabular}
\caption{Dynkin diagrams of classical algebras for the words shown; $H(Y)=Y\oplus Y^*$.}\label{fig:classical}
\end{figure}

\begin{proposition}\label{prop:matrix}
\begin{enumerate}[leftmargin=*,label=\rm{(\alph*)}]
\item Let $Y=Y_1\oplus\dots\oplus Y_n$, $n\geq2$, with $\delta=\dim Y\neq0$. Then $\fsl(Y)$ is strongly semisimple and simple, its Killing form is $2\delta\tr_Y$, and $\cD^{2\delta}_{\fsl}(Y_1,\dots,Y_n)$ is one of its Dynkin diagrams.
\item Let $W=A\oplus Y\oplus Y^*$ with its symmetric form, $n\geq1$, and $\kappa=\dim W-2\neq0$. Then $\fso(W)$ is strongly semisimple with Killing form $\kappa\tr_W$, and $\fso(W)\cong\ff^{\,k}\times\fg(\cD^{2\kappa}_{\fso}(A;Y_1,\dots,Y_n))$, where $k$ is the number of removed squares. It is simple unless $W=4\cdot\one$ or $W=2\,\Pi X$.
\end{enumerate}
\end{proposition}
\begin{proof}
The identities $K_{\fgl(Y)}(x,y)=2\delta\tr(xy)-2\tr(x)\tr(y)$ and $K_{\fso(W)}(x,y)=\kappa\tr_W(xy)$ are proved as in $\Vec$, from $\fgl(Y)=Y\otimes Y^*$ and $\fso(W)=\Lambda^2W$, and the trace form is non-degenerate on $\fsl(Y)$ for $\delta\neq0$ and on $\fso(W)$. Let $\ft$ be the torus of scalars on the blocks $Y_k$, of trace zero in case (a), and acting on $Y_k^*$ by the opposite scalar in case (b). Its centralizer is $\fh=\fsl(Y)\cap\bigoplus_k\fgl(Y_k)$, resp.\ $\fh=\fso(A)\oplus\bigoplus_k\fgl(Y_k)$, and $\fh_{\cl}=\ft$; so $\ft$ is a maximal torus of $\fg_{\cl}$ and $\fh$ is a split Cartan subalgebra \cite{SC}*{Theorem 2.10}. Here $\fgl(Y_k)=\Bbbk\oplus\ff$ for $k\in U_Y$, $\fso(X)=\ff$ and $\fso(\one\oplus X)=\ff\times\ff$. The roots and root spaces are
\begin{align*}
 &e_k-e_l:\ Y_k\otimes Y_l^*, & &\pm(e_k+e_l):\ Y_k\otimes Y_l, & &\pm e_k:\ Y_k\otimes A, & &\pm2e_k:\ \Lambda^2Y_k ,
\end{align*}
the last three for $\fso(W)$ only, where $\Lambda^2Y_k$ is $0$, $\one$, $X$, $\one$ for $Y_k=\one,\Pi,X,\Pi X$. The simple roots listed after \Cref{def:word-data} form a basis as in \Cref{thm:SC}\ref{it:SC-recognition}. The Killing form on $\ft$ is $\tau\sum_kd_kt_kt'_k$ with $\tau=2\delta$, resp.\ $2\kappa$, which gives $(e_k,e_l)=\delta_{kl}\gamma_k$. The trace form of $Y_k$ on $\ff\subset\fgl(Y_k)$ is $(d_k/3)K_\ff$, which gives $a_k=3\gamma_k$. The trace form of $A$ on $\fso(A)$ is $K_\ff$ for $A=X$, and $\tfrac12K_\ff$ on each factor for $A=\one\oplus X$: the two factors are exchanged by an element of $O(\one\oplus X)$ and their diagonal is $\fso(X)$. Simplicity follows from \Cref{prop:simple}: the diagram is disconnected only for $A=0$, $n=2$, $Y_1=Y_2=\one$, and a square is removed only for $A=0$, $n=1$, $Y_1=\Pi X$.
\end{proof}

In particular $\fso(X)\cong\ff$ and $\fso(\one\oplus X)\cong\ff\times\ff$ have rank zero, and $\fsl(Y)\cong\fsl(\Pi Y)$ since $\fgl(Y)=\fgl(\Pi Y)$.

\begin{lemma}\label{lem:word-data}
Let $\cD$ be a word datum with parameter $\tau$.
\begin{enumerate}[leftmargin=*,label=\rm{(\alph*)}]
\item\label{it:word-refl} For $i<n$, the reflection $r_i(\cD)$ is the word datum with the same $\tau$ and $A$ of the word with $Y_i$ and $Y_{i+1}$ exchanged. In cases \textup{(B)} and \textup{(C)}, $r_n(\cD)=\cD$; in case \textup{(D)}, $r_n$ exchanges $Y_{n-1}$ and $Y_n$.
\item\label{it:word-roots} $\cD$ is admissible. Its roots and root spaces are those listed in the proof of \Cref{prop:matrix}; its real roots form the root system $A_{n-1}$ for $\cD_{\fsl}$, $B_n$ for $\cD_{\fso}$ with $A\neq0$, and $C_n(I)=\{\pm e_k\pm e_l\}\cup\{\pm2e_k:k\in I\}$ with $I=\{k:Y_k\neq\one\}$ for $\cD_{\fso}$ with $A=0$.
\item\label{it:word-killing} If $G$ is invertible, then $K_{\fg(\cD)}|_{\ft}=(\tau_0/\tau)K_\cD|_{\ft}$, where $\tau_0=2\sum_kd_k$ for $\cD_{\fsl}$ and $\tau_0=2(\dim A+2\sum_kd_k-2)$ for $\cD_{\fso}$; and $\cD$ is strongly semisimple if and only if $\tau=\tau_0$.
\item\label{it:word-unique} For $n\geq3$, the datum $\cD^\tau_{\fsl}(Y_1,\dots,Y_n)$ determines $\tau$ and the word up to replacing $(\tau;Y_k)$ by $(-\tau;\Pi Y_k)$, and the datum $\cD^\tau_{\fso}(A;Y_1,\dots,Y_n)$ determines $\tau$, $A$ and the word.
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{it:word-refl} The scalars \eqref{eq:recursion} are homogeneous in $(G,a)$, so reflections commute with rescaling, and the word data of a given word and $A$ are rescalings of one another. The entries of $r_i(\cD)$ at two vertices $j,k$ depend only on the restriction of $\cD$ to $i,j,k$, and $\cD$ is the restriction of the word datum, with the same $\tau$ and $A$, of the word $Y_0,Y_1,\dots,Y_n$ for any $Y_0$. Choosing $Y_0$ suitably, we may assume that $\delta\neq0$, resp.\ $\kappa\neq0$, in \Cref{prop:matrix}, and that $\tau=2\delta$, resp.\ $2\kappa$. Then $\cD$ is the datum of $\fsl(Y)$, resp.\ $\fso(W)$, for the base $B$ of \Cref{prop:matrix}, and by the proof of \Cref{thm:isomorphism} $r_i(\cD)$ is its datum for the base $s_i(B)$, whose positive roots are the positive roots for $B$ that are not multiples of $\alpha_i$, and the negative multiples of $\alpha_i$. For $i<n$ this is the positive system of the word with $Y_i$ and $Y_{i+1}$ exchanged. For $i=n$ it is obtained by changing the sign of $e_n$ in cases (B) and (C), which does not change the word because $Y_n^*\cong Y_n$, and by replacing $(e_{n-1},e_n)$ by $(-e_n,e_{n-1})$ in case (D). So the claim follows from \Cref{prop:matrix} for the new word.

\ref{it:word-roots} By \ref{it:word-refl} the objects of $\mathcal W(\cD)$ are the word data of the reorderings, the $s_i$ act on the $e_k$ by transpositions and sign changes, and the rays are given by \Cref{tab:vertices}. Conditions \ref{it:A2} and \ref{it:A3} are clear for these roots.

\ref{it:word-killing} As in the proof of \Cref{thm:data}\ref{it:data-c}, $K_{\fg(\cD)}|_\ft=\sum_\beta\dim(\fg_\beta)\,\beta\otimes\beta$. By \ref{it:word-roots} this sum is the same as for the matrix algebras, namely $\tau_0\sum_kd_k\,e_k\otimes e_k$, while $K_\cD|_\ft=\tau\sum_kd_k\,e_k\otimes e_k$. So $\tau=\tau_0$ if $\cD$ is strongly semisimple. Conversely $\cD^{\tau_0}$, $\tau_0\neq0$, is strongly semisimple by \Cref{prop:matrix}.

\ref{it:word-unique} The matrix $G$ gives $\gamma_2=-g_{12}$ and then all $\gamma_k$. The parities $\varepsilon_i$ give the $|Y_k|$ up to a simultaneous change, and the squares give $U_Y$; then the $d_k$ and $\tau=(\gamma_kd_k)^{-1}$ are determined, up to a common sign. For $\cD_{\fso}$ the last vertex distinguishes the cases (B), (C), (D) and fixes the parity of $Y_n$ and the squares $U_A$.
\end{proof}

\section{Proof of the classification}\label{sec:proof}

By the last paragraph of \Cref{sec:groupoid}, we have to find the orbits of connected admissible data with $G$ invertible satisfying \eqref{eq:trace}. Rank one is \Cref{prop:rank-one}. In rank at least two the root system of such a datum is one of those classified by Cuntz and Heckenberger, and we determine the data over each root system.

\subsection{The root systems}\label{sec:root-systems}
Let $\cD$ be a connected admissible datum of rank $r\geq2$. The Cartan graph of $\mathcal W(\cD)$ is connected, its Cartan matrices are indecomposable (\Cref{cor:first-step}), and its real roots form a finite irreducible root system (\Cref{thm:finite-type}). Its simply connected covering is therefore one of the Cartan graphs of \cite{CH}*{Theorem 1.1}.

% CHECK: the numbers of [CH2, Proposition 6.5, Theorem 6.6] and [CH3, Theorem 3.4] are those of the arXiv versions.
\emph{Rank two.} These Cartan graphs correspond to the triangulations of a convex $n$-gon by non-intersecting diagonals, up to rotations and reflections \cite{CH2}*{Theorem 6.6}, \cite{CH3}*{Theorem 3.4}. Here $n$ is the number of positive real roots at each object, and the numbers of triangles at the consecutive vertices of the polygon are the integers $-c_{12}$ and $-c_{21}$ of consecutive objects, taken alternately \cite{CH2}*{Proposition 6.5}. By \ref{it:A3}, the positive real roots have distinct images in the projective line over $\F$, which has six points, so $n\leq6$. Up to symmetry there is one triangulation for each of $n=3,4,5$, and there are three for $n=6$, with triangle numbers $(1,3,1,3,1,3)$, $(4,1,2,2,2,1)$ and $(2,1,3,2,1,3)$. The last one has an object with positive real roots $\alpha_1$, $\alpha_2$, $\alpha_1+\alpha_2$, $2\alpha_1+\alpha_2$, $3\alpha_1+\alpha_2$, $5\alpha_1+2\alpha_2$, and is excluded by \ref{it:A3}. In the other five cases some object of $\mathcal W(\cD)$ has, after renumbering its vertices, the positive real roots
\begin{align*}
A_2&=\{\alpha_1,\ \alpha_2,\ \alpha_1+\alpha_2\}, & B_2&=A_2\cup\{2\alpha_1+\alpha_2\}, & P_5&=B_2\cup\{3\alpha_1+\alpha_2\},\\
G_2&=P_5\cup\{3\alpha_1+2\alpha_2\}, & P_6&=P_5\cup\{4\alpha_1+\alpha_2\}.
\end{align*}

\emph{Rank at least three.} By the description of the series in \cite{CH}*{\S3.2} and of the sporadic Cartan graphs in \cite{CH}*{Theorem 4.1 and Appendix B}, some object of $\mathcal W(\cD)$ has, after renumbering its vertices, one of the following sets of positive real roots, in the coordinates of its simple roots:
\begin{itemize}[leftmargin=*]
\item $A_r$, with simple roots $e_i-e_{i+1}$, $1\leq i\leq r$;
\item $B_r$, with simple roots $e_i-e_{i+1}$, $i<r$, and $e_r$;
\item $C_r(I)=\{e_k\pm e_l:k<l\}\cup\{2e_k:k\in I\}$ with $r\in I\subseteq\{1,\dots,r\}$, with simple roots $e_i-e_{i+1}$, $i<r$, and $2e_r$;
\item $D_r=C_r(\emptyset)$, with simple roots $e_i-e_{i+1}$, $i<r$, and $e_{r-1}+e_r$;
\item one of the $74$ sporadic sets listed in \cite{CH}*{Appendix B}: $50$, $11$, $6$, $4$, $2$, $1$ sets in ranks $3,\dots,8$.
\end{itemize}
Here $C_r(I)$ is the set $\Psi_{r,I\setminus\{r\}}$ of \cite{CH}*{Definition 3.9}, and the Cartan graph of the series with $s$ roots $2e_k$, $1\leq s\leq r$, has objects with the root sets $C_r(I)$ for all $I\ni r$ with $|I|=s$ \cite{CH}*{Proposition 3.15 and Definition 3.17}. Note that $D_3=A_3$.

\subsection{Diagrams over a root system}\label{sec:fibres}
For a finite set $R\subset\N^r$ let $\mathcal F(R)$ be the set of admissible data of rank $r$ whose set of positive real roots is $R$. If $\cD\in\mathcal F(R)$, then $\cD|_{\{1,\dots,k\}}\in\mathcal F(R\cap\Z^k)$ for all $k\leq r$, by \Cref{prop:admissible}\ref{it:adm-d}. So $\mathcal F(R)$ is obtained by adding one vertex at a time:
\begin{itemize}[leftmargin=*]
\item the vertex $k$ is one of the vertices of \Cref{prop:rank-one}, of which there are $68$ with labels in $\F$;
\item each of its squares is new or is a square of $\cD|_{\{1,\dots,k-1\}}$ with the same label, and it shares at most one square with each vertex $j<k$ (\Cref{cor:first-step});
\item the Cartan integers $c_{jk}$ and $c_{kj}$ are read off from $R$, and $g_{jk}\in\F$ is such that the two strings have these lengths; in particular $g_{jk}=0$ and $J_j\cap J_k=\emptyset$ if $\alpha_j+\alpha_k\notin R$;
\item whether the datum lies in $\mathcal F(R\cap\Z^k)$ is decided as in \Cref{prop:admissible}\ref{it:adm-b}.
\end{itemize}

\begin{proposition}\label{prop:fibres}
\begin{enumerate}[leftmargin=*,label=\rm{(\alph*)}]
\item\label{it:fib-low} For the root systems $R$ of \Cref{tab:fibres} other than $A_2$ and $A_3$, the set $\mathcal F(R)$, the orbits of strongly semisimple data that meet it, and those among them that contain no word datum of \Cref{prop:matrix} have the cardinalities shown.
\item\label{it:fib-sporadic} For the $74$ sporadic sets $R$, the set $\mathcal F(R)$ contains strongly semisimple data for $19$ sets, namely $7$, $6$, $3$, $2$, $1$, $0$ in ranks $3,\dots,8$, and these form $10$, $7$, $3$, $2$, $1$, $0$ orbits.
\end{enumerate}
\end{proposition}
\begin{proof}
This is the procedure above for each $R$, followed by the test \eqref{eq:trace} and the comparison of orbits; see \Cref{sec:computations}.
\end{proof}

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{l|ccccc|ccccc}
$R$ & $A_2$ & $B_2$ & $P_5$ & $G_2$ & $P_6$ & $A_3$ & $B_3$ & $C_3(\{3\})$ & $C_3(\{2,3\})$ & $C_3$\\\hline
positive real roots & $3$ & $4$ & $5$ & $6$ & $6$ & $6$ & $9$ & $7$ & $8$ & $9$\\
$|\mathcal F(R)|$ & $132$ & $224$ & $4$ & $32$ & $16$ & $512$ & $768$ & $28$ & $36$ & $112$\\
strongly semisimple orbits & $9$ & $27$ & $1$ & $5$ & $4$ & $14$ & $48$ & $2$ & $5$ & $9$\\
without word data & $0$ & $1$ & $1$ & $5$ & $4$ & $0$ & $0$ & $0$ & $0$ & $1$
\end{tabular}
\smallskip
\caption{Diagrams over the root systems of rank two and over the series in rank three. The columns $A_2$ and $A_3$ follow from \Cref{prop:series}\ref{it:series-A} and \Cref{lem:word-data}.}\label{tab:fibres}
\end{table}

\begin{proposition}\label{prop:series}
Let $\cD$ be an admissible datum of rank $r$.
\begin{enumerate}[leftmargin=*,label=\rm{(\alph*)}]
\item\label{it:series-A} If $r\geq2$ and the positive real roots of $\cD$ are $A_r$, then $\cD=\cD^\tau_{\fsl}(Y_1,\dots,Y_{r+1})$ for some word and some $\tau$, or $r=2$ and $\cD=\cD^\tau_{\fso}(0;X,\one)$ for some $\tau$.
\item\label{it:series-BC} If $r\geq4$ and the positive real roots of $\cD$ are $B_r$, or $C_r(I)$ with $r\in I$, then $\cD=\cD^\tau_{\fso}(A;Y_1,\dots,Y_r)$ for some word, some $\tau$ and some $A$, in case \textup{(B)}, resp.\ \textup{(C)}.
\item\label{it:series-D} If $r\geq4$ and the positive real roots of $\cD$ are $D_r$, then $\cD=\cD^\tau_{\fso}(0;\one,\dots,\one)$ for some $\tau$.
\end{enumerate}
\end{proposition}
\begin{proof}
\ref{it:series-A} Put $n=r+1$, so that the real roots are the $e_i-e_j$ with $i\neq j$ in $\{1,\dots,n\}$. For a real root $\beta$ write $\fg(\cD)_\beta\cong M(\beta,\varepsilon_\beta,J_\beta)$; then $(\varepsilon_{-\beta},J_{-\beta})=(\varepsilon_\beta,J_\beta)$ by \Cref{def:reflection}, and we write $\varepsilon_{ij}$ and $J_{ij}$ for $\beta=e_i-e_j$. We regard $J_{ij}$ as the set of squares on the edge $\{i,j\}$ of the complete graph on $\{1,\dots,n\}$. Every root is a multiple of a real root (\Cref{thm:finite-type}), so a primitive element of $Q$ is a root only if it is a real root.

For every ordering $i_1,\dots,i_n$ of $\{1,\dots,n\}$ there is an object of $\mathcal W(\cD)$ whose simple roots, as elements of $Q$, are $\beta_k=e_{i_k}-e_{i_{k+1}}$: its Cartan integers are those of $A_r$, because $\beta_l+m\beta_k$ is primitive, so the reflection at its vertex $k$ exchanges $i_k$ and $i_{k+1}$. By \Cref{prop:reflection} the vertices of this object are $(\varepsilon_{\beta_k},J_{\beta_k})$, its matrix is $((\beta_k,\beta_l))$, and its squares have the labels $a_u$. Thus \Cref{prop:recursion} and \Cref{cor:first-step} apply to any two real roots that belong to such a chain.

\emph{Step 1.} Let $i,j,k,l$ be distinct. Since $(e_i-e_j)+(e_k-e_l)$ is not a root, $(e_i-e_j,e_k-e_l)=0$ and $J_{ij}\cap J_{kl}=\emptyset$: disjoint edges are orthogonal and carry no common square.

\emph{Step 2.} Let $i,j,k$ be distinct. The root space of $e_i-e_k=(e_i-e_j)+(e_j-e_k)$ is a simple summand of the tensor product of the other two, so by \eqref{eq:fusion}
\[
 \varepsilon_{ik}=\varepsilon_{ij}+\varepsilon_{jk},\qquad J_{ij}\triangle J_{jk}\subseteq J_{ik}\subseteq J_{ij}\cup J_{jk}.
\]
The first relation gives $\sigma_1,\dots,\sigma_n\in\{0,1\}$ with $\varepsilon_{ij}=\sigma_i+\sigma_j$, unique up to a simultaneous change. The second one says that no square lies on exactly one edge of a triangle.

\emph{Step 3.} Let $u$ be a square, and let $E_u\neq\emptyset$ be the set of edges carrying $u$. Any two edges in $E_u$ meet, by Step 1, and every triangle containing an edge in $E_u$ contains a second one, by Step 2. In particular $E_u$ contains two edges $\{c,j\}$, $\{c,k\}$. If $n\geq4$, then $\{j,k\}\notin E_u$: for $l\notin\{c,j,k\}$ the triangle $\{j,k,l\}$ would have a second edge in $E_u$, but $\{j,l\}$ does not meet $\{c,k\}$ and $\{k,l\}$ does not meet $\{c,j\}$. If $n=3$ we assume here that no square lies on the three edges; the other case is Step 5. Hence all edges in $E_u$ contain $c$. For $l\neq c,j$, the second edge of the triangle $\{c,j,l\}$ in $E_u$ must be $\{c,l\}$. So $E_u$ consists of all the edges at one point $c(u)$. If $c(u)=c(v)=c$ with $u\neq v$, the roots $e_j-e_c$ and $e_c-e_k$ share two squares, contradicting \Cref{cor:first-step}. Therefore $J_{ij}=U_i\cup U_j$ for pairwise disjoint sets $U_1,\dots,U_n$ with at most one element. Let $Y_k$ be the simple object of parity $\sigma_k$ that involves $X$ exactly when $U_k\neq\emptyset$, and $d_k=\dim Y_k=(-1)^{\sigma_k}3^{|U_k|}$. Then $\varepsilon$ and $J$ are those of the word data of $Y_1,\dots,Y_n$.

\emph{Step 4.} For distinct $i,j,k$, the scalar $-(e_i-e_j,e_j-e_k)$ is symmetric in $i$ and $k$, and it does not change when $i$ or $k$ is replaced by a fourth index, by Step 1; so it depends only on $j$, and we call it $\gamma_j$. Then $(e_i-e_j,e_i-e_j)=(e_i-e_j,e_i-e_k)+(e_i-e_j,e_k-e_j)=\gamma_i+\gamma_j$, and with Step 1 this shows that the form on $Q$ is the restriction of $(e_k,e_l)=\delta_{kl}\gamma_k$. It remains to see that $a_u=3\gamma_j$ for $u\in U_j$ and that $d_j\gamma_j$ does not depend on $j$.

Let $\alpha=e_i-e_j$ and $\beta=e_j-e_k$, with root spaces $\ttV_\alpha$ and $\ttV_\beta$, whose common squares are $U_j$. The string of $\beta$ through $\alpha$ is $P_0=\ttV_\beta$, $P_1=\fg_{\alpha+\beta}$, $P_2=0$, and the squares of $P_1$ are $U_i\cup U_k$, so $P_1=T_\emptyset$. By \eqref{eq:recursion}, $s_1(T_I)=\gamma_j+a(U_j)-3a(I)$ for $I\subseteq U_j$, where $a(I)=\sum_{u\in I}a_u$. If $U_j=\{u\}$, then $s_1(T_{\{u\}})=\gamma_j-2a_u$ vanishes, that is, $a_u=3\gamma_j$. In both cases $s_1(P_1)=d_j^2\gamma_j$. The summands of $\ttV_\alpha\otimes P_1$ are the $T_I$ with $I\subseteq U_i$, and $\omega_{T_I}(\ttV_\alpha,P_1)=\gamma_i-a(U_i)+3a(I)$. In \eqref{eq:crossing} the square in $U_j$ contributes $2$ and the square in $U_i$ contributes $(-1)^{|I|}$. With $a_u=3\gamma_i$ for $u\in U_i$, \eqref{eq:recursion} becomes
\[
 s_2(T_I)=(-1)^{\sigma_i+|I|}\,(d_j\gamma_j-d_i\gamma_i)\qquad(I\subseteq U_i).
\]
Since $P_2=0$, we get $d_i\gamma_i=d_j\gamma_j$ for all $i\neq j$. So $\gamma_k=(\tau d_k)^{-1}$ with $\tau\in\F^\times$, as $\gamma_j\neq0$ because $\alpha+\beta$ is a root, and $\cD=\cD^\tau_{\fsl}(Y_1,\dots,Y_n)$.

\emph{Step 5.} Let $n=3$ and suppose that a square $u$ lies on the three edges. Any two edges are, up to signs, consecutive roots of a chain, so by \Cref{cor:first-step} they have no other common square, and by Step 2 there is no other square: $J_{ij}=\{u\}$ for all $i\neq j$. For distinct $i,j,k$, the root space of $e_i-e_k$ is the summand $T_{\{u\}}$ of the product of those of $e_i-e_j$ and $e_j-e_k$, so $s_1(T_\emptyset)=-(e_i-e_j,e_j-e_k)+a_u$ vanishes. Hence $(e_i-e_j,e_j-e_k)=a_u$, and $(e_i-e_j,e_i-e_j)=-(e_i-e_j,e_j-e_k)-(e_i-e_j,e_k-e_i)=3a_u$. An odd vertex with one square and $\lambda=3a_u$ does not occur in \Cref{tab:vertices}. So the two vertices of $\cD$ are even, with the common square $u$, and $\cD=\cD^\tau_{\fso}(0;X,\one)$ with $\tau=a_u^{-1}$.

\ref{it:series-BC} and \ref{it:series-D} In the coordinates of \Cref{sec:root-systems}, the real roots are the $\pm e_k\pm e_l$ with $k\neq l$ and those in $S$, where $S=\{\pm e_k\}$ for $B_r$, $S=\{\pm2e_k:k\in I\}$ for $C_r(I)$ and $S=\emptyset$ for $D_r$. We write $(\varepsilon_\beta,J_\beta)$ for the root space of a real root $\beta$, as before.

Let $i_1,\dots,i_r$ be an ordering of $\{1,\dots,r\}$, let $\eta\in\{\pm1\}^r$ and put $\tilde e_k=\eta_ke_k$. Let $\beta_k=\tilde e_{i_k}-\tilde e_{i_{k+1}}$ for $k<r$, and let $\beta_r$ be $\tilde e_{i_r}$ for $B_r$, and $2\tilde e_{i_r}$ if $i_r\in I$ or $\tilde e_{i_{r-1}}+\tilde e_{i_r}$ if $i_r\notin I$ for $C_r(I)$ and $D_r$. These roots form a basis of $Q$, and every root that is positive for a linear form $f$ with $f(\tilde e_{i_1})>\dots>f(\tilde e_{i_r})>0$ is a non-negative integral combination of them. By \Cref{lem:bases} they are the simple roots of an object of $\mathcal W(\cD)$, and as in \ref{it:series-A}, \Cref{prop:recursion} and \Cref{cor:first-step} apply to them. The sub-datum of this object on its first $r-1$ vertices is admissible, and its real roots are the $\tilde e_k-\tilde e_l$, of type $A_{r-1}$ (\Cref{prop:admissible}\ref{it:adm-d}). Since $r-1\geq3$, Steps 1 to 4 give pairwise disjoint sets $U^\eta_k$ with at most one element and scalars $\gamma^\eta_k\neq0$ such that, for distinct $k,l,m$,
\[
 J_{\tilde e_k-\tilde e_l}=U^\eta_k\cup U^\eta_l,\qquad(\tilde e_k-\tilde e_l,\tilde e_l-\tilde e_m)=-\gamma^\eta_l,\qquad a_u=3\gamma^\eta_k\quad(u\in U^\eta_k),
\]
and $3^{|U^\eta_k|}\gamma^\eta_k=\pm3^{|U^\eta_l|}\gamma^\eta_l$, with the sign $+$ exactly when $\tilde e_k-\tilde e_l$ is even.

Now $U^\eta_k=J_{\tilde e_k-\tilde e_l}\cap J_{\tilde e_k-\tilde e_m}$ involves only $\eta_k$, $\eta_l$, $\eta_m$, for any choice of $l$ and $m$. As $r\geq4$, it does not change when $\eta$ is changed at one index $p\neq k$. It does not change either when $\eta$ is replaced by $-\eta$, because $J_{-\beta}=J_\beta$. So it does not depend on $\eta$, and the same holds for $\gamma^\eta_l$. We write $U_k$ and $\gamma_k$. Thus $J_{\pm e_k\pm e_l}=U_k\cup U_l$ for $k\neq l$, and expanding $(\tilde e_k-\tilde e_l,\tilde e_l-\tilde e_m)=-\gamma_l$ for all signs gives $(e_k,e_l)=\delta_{kl}\gamma_k$. Choose $\tau$ and $\sigma_1,\dots,\sigma_r\in\{0,1\}$ with $(-1)^{\sigma_k}3^{|U_k|}\gamma_k=\tau^{-1}$ for all $k$; they are determined up to replacing $(\tau,\sigma_k)$ by $(-\tau,\sigma_k+1)$. Let $Y_k$ be the simple object of parity $\sigma_k$ that involves $X$ exactly when $U_k\neq\emptyset$. Then the root space of $\pm e_k\pm e_l$ is $(\sigma_k+\sigma_l,U_k\cup U_l)$, and the first $r-1$ vertices of $\cD$, with the entries of $G$ between them, are those of $\cD^\tau_{\fsl}(Y_1,\dots,Y_r)$. It remains to find the last vertex.

\emph{Type $D$.} For $k\neq l$ there is a base ending in $e_k-e_l$, $e_k+e_l$. The sum $2e_k$ of these two roots is not a root, so by \Cref{cor:first-step} they are orthogonal and have no common square: $\gamma_k=\gamma_l$ and $U_k\cup U_l=\emptyset$. Hence we may take all $\sigma_k=0$, and $\cD=\cD^\tau_{\fso}(0;\one,\dots,\one)$.

\emph{Type $C$.} The last vertex is $\alpha_r=2e_r$. The root space of $e_{r-1}+e_r=\alpha_{r-1}+\alpha_r$ is a summand of the product of those of $\alpha_{r-1}$ and $\alpha_r$, and it has the parity and the squares of $\alpha_{r-1}$; by \eqref{eq:fusion}, $\varepsilon_r=0$ and $J_r\subseteq U_{r-1}\cup U_r$. Since $\alpha_{r-2}+\alpha_r$ is not a root, $J_r\cap U_{r-1}=\emptyset$. So $J_r\subseteq U_r$. Choosing the sign of $\tau$ such that $\sigma_r=1$ if $J_r=\emptyset$ and $\sigma_r=0$ otherwise, we get $Y_r\neq\one$ and $\cD=\cD^\tau_{\fso}(0;Y_1,\dots,Y_r)$.

\emph{Type $B$.} Let $(\varepsilon'_k,J'_k)$ be the root space of $e_k$. In a base ending in $e_m-e_l$, $e_l-e_k$, $e_k$, the first and the third root have no common square, so $J'_k\cap U_l=\emptyset$ for $l\neq k$. The root space of $e_l=(e_l-e_k)+e_k$ is a summand of the product of the other two, so $\varepsilon'_l=\varepsilon'_k+\sigma_k+\sigma_l$ and $J'_k\triangle(U_k\cup U_l)\subseteq J'_l$. As $J'_l\cap U_k=\emptyset$, this gives $U_k\subseteq J'_k$ and $J'_k\setminus U_k\subseteq J'_l\setminus U_l$. Hence $J'_k=U_k\sqcup W$ for a set $W$ that does not depend on $k$ and is disjoint from all $U_l$, and we choose the sign of $\tau$ such that $\varepsilon'_k=\sigma_k$.

Let $\alpha=e_r$ and $\beta=e_{r-1}-e_r$ be the last two simple roots. The string of $\beta$ through $\alpha$ is $P_0=\ttV_\beta$, $P_1=\fg_{e_{r-1}}$, $P_2=\fg_{e_{r-1}+e_r}$, with squares $U_{r-1}\cup U_r$, $U_{r-1}\cup W$ and $U_{r-1}\cup U_r$. The common squares of $\ttV_\alpha$ and $\ttV_\beta$ are $U_r$, and $P_1=T_\emptyset$, so $s_1(P_1)=\gamma_r+a(U_r)=(1+3|U_r|)\gamma_r$ by \eqref{eq:recursion}. The summands of $\ttV_\alpha\otimes P_1$ are the $T_I$ with $I\subseteq W$, and $\omega_{T_I}(\ttV_\alpha,P_1)=-a(W)+3a(I)$ because $(e_r,e_{r-1})=0$. In \eqref{eq:crossing} the square in $U_r$ contributes $2$ and the squares in $W$ contribute $(-1)^{|I|}$. Since $(1+3|U_r|)\,2^{|U_r|}=3^{|U_r|}$ in $\F$ and $(-1)^{\sigma_r}3^{|U_r|}\gamma_r=\tau^{-1}$, we get
\[
 s_2(T_I)=a(W)-3a(I)+(-1)^{|I|}\tau^{-1}\qquad(I\subseteq W).
\]
As $P_2=T_\emptyset$, this vanishes for $I\neq\emptyset$. The singletons give $a_w=a$ for all $w\in W$, with $(|W|-3)a=\tau^{-1}$, and if $|W|\geq2$ the pairs give $(|W|-6)a=-\tau^{-1}$. Hence $|W|\leq2$, with $a=2/\tau$ if $|W|=1$ and $a=4/\tau$ if $|W|=2$. These are the squares $U_A$ of \Cref{def:word-data} for $A=\one$, $X$, $\one\oplus X$, and $\cD=\cD^\tau_{\fso}(A;Y_1,\dots,Y_r)$.
\end{proof}

The bounds on the rank are sharp. In rank two, $\cD^\tau_{\fso}(0;X,\one)$ is the datum of $\fso(H(X\oplus\one))$, in which one square is common to the three positive roots. By the computations of \Cref{prop:fibres}, the elements of $\mathcal F(B_2)$, $\mathcal F(B_3)$ and $\mathcal F(C_3(I))$ are word data up to renumbering, with two exceptions up to rescaling: the datum of $\fv_{2,7}$ in $\mathcal F(B_2)$ and that of $\fv_{3,9}$ in $\mathcal F(C_3)$. In the latter the roots $e_k-e_l$ carry the configuration of Step 5.

\subsection{End of the proof}

\begin{proof}[Proof of \Cref{thm:A}]
The first assertion is \cite{ACEOPS}*{Theorem 4.10}. A simple strongly semisimple Lie algebra of rank zero is $\ff$, and one of rank $r\geq1$ is $\fg(\cD)$ for a connected strongly semisimple datum $\cD$, unique up to reflections and renumbering (\Cref{thm:data,thm:isomorphism,prop:simple}). Rank one is \Cref{prop:rank-one}. Let $r\geq2$. Replacing $\cD$ by another object of $\mathcal W(\cD)$, its set $R$ of positive real roots is one of those of \Cref{sec:root-systems}, where in rank three we take $I=\{3\}$, $\{2,3\}$ or $\{1,2,3\}$.

If $R$ is $B_2$, $P_5$, $G_2$, $P_6$, $B_3$ or $C_3(I)$, or is sporadic, the orbit of $\cD$ is one of those of \Cref{prop:fibres}: there are $27+1+5+4=37$ of them in rank two, $48+2+5+9=64$ over $B_3$ and the $C_3(I)$, and $10$, $7$, $3$, $2$, $1$, $0$ over the sporadic sets of ranks $3,\dots,8$. In all other cases $\cD$ is a word datum by \Cref{prop:series}, with $\tau=\tau_0\neq0$ by \Cref{lem:word-data}\ref{it:word-killing}, so $\fg(\cD)$ is $\fsl(Y)$ or $\fso(W)$ by \Cref{prop:matrix}. Conversely, the algebras in (a) and (b) are simple and strongly semisimple by \Cref{prop:matrix}. The orbits of \Cref{prop:rank-one} and \Cref{prop:fibres} without word data are $4$ in rank one, $1+1+5+4=11$ in rank two, one over $C_3$ and the sporadic ones; these are the $39$ algebras of (c).

It remains to find the isomorphisms among the classical algebras. By \Cref{thm:isomorphism} isomorphic algebras have the same orbit of data, and by \Cref{lem:word-data}\ref{it:word-refl} the orbit of a word datum consists of the word data of the reorderings of the word. For $r\geq3$ a word datum determines $Y$ up to $\Pi$, resp.\ $W$, by \Cref{lem:word-data}\ref{it:word-unique}, and the root system $A_r$ is different from $B_r$ and $C_r(I)$ except for $A_3=D_3$, which gives $\fsl(4\cdot\one)\cong\fso(6\cdot\one)$. For $r\leq2$ the coincidences among the orbits of the word data were found by comparing these data (\Cref{sec:computations}); they are the other isomorphisms of the statement.
\end{proof}

\begin{proof}[Proof of \Cref{thm:B}]
(i) is \Cref{thm:data}, (ii) is \Cref{prop:recursion}, (iii) is \Cref{prop:reflection}, \Cref{thm:finite-type} and \Cref{thm:isomorphism}, and (iv) is \Cref{thm:data}\ref{it:data-c} and \Cref{thm:finite-type}; the identities \eqref{eq:intro-trace} are \eqref{eq:trace}.
\end{proof}

The numbers of \Cref{tab:counts} follow. In ranks two and three they are $46$ and $14+64+10=88$, by \Cref{tab:fibres}. For $r\geq4$, the algebras $\fsl(Y)$ of rank $r$ correspond to the multisets of $r+1$ blocks with $\dim Y\neq0$ up to $\Pi$, and the algebras $\fso(W)$ to the pairs of $A$ and a multiset of $r$ blocks with $\dim W\neq2$. This gives $22$, $34$, $48$, $66$ and $112$, $180$, $268$, $384$ algebras in ranks $4,\dots,7$.

\subsection{The computations}\label{sec:computations}
The comparison of the word data of rank at most two and \Cref{prop:fibres} are finite computations with the recursion of \Cref{prop:recursion} over $\F$. They were carried out by the programs accompanying this paper, which implement:
\begin{itemize}[leftmargin=*]
\item strings, rays and reflections (\Cref{prop:recursion}, \Cref{def:reflection});
\item the admissibility test of \Cref{prop:admissible}\ref{it:adm-b}, which closes the set of roots under the reflections of all objects and rejects a datum only for a violation of \ref{it:A1}, \ref{it:A2} or \ref{it:A3};
\item the construction of $\mathcal F(R)$ of \Cref{sec:fibres};
\item the trace identities \eqref{eq:trace}, a canonical form of a datum up to renumbering, and the orbits.
\end{itemize}
The sets $\mathcal F(R\cap\Z^k)$ that occur have at most $768$ elements, the maximum being $|\mathcal F(B_3)|$. The following checks are not used in the proofs. \Cref{tab:vertices} was recomputed, and the formulas of \Cref{lem:two-steps} and the list of \Cref{prop:linear} were verified for all labels in $\F$. The sets $\mathcal F(A_2)$, $\mathcal F(A_3)$, $\mathcal F(A_4)$, $\mathcal F(B_4)$, $\mathcal F(D_4)$, and $\mathcal F(C_4(I))$ for one set $I$ of each cardinality, were also computed; they consist of the word data of \Cref{prop:series}. The two formulas for $s_2(T_I)$ in the proof of \Cref{prop:series} were compared with the program for all blocks and all labels in $\F^\times$. The $74$ sets of \cite{CH}*{Appendix B}, as we entered them, are closed under the reflections of their Cartan graphs, irreducible, pairwise inequivalent and different from the root sets of the series. The Killing forms of \Cref{prop:matrix} were recovered from \eqref{eq:trace} for all words of rank at most four.

The evaluations of the formulas of \Cref{def:contraction} in \Cref{thm:realization}, \Cref{rem:super-foldings} and \Cref{rem:unfolding} are short enough to be done by hand. They were also carried out by the program \texttt{contractions.py}, for all contractible sets of all Dynkin diagrams of $\mathfrak e_6$, $\mathfrak e_7$, $\mathfrak f_4$, $\mathfrak g_2$, $F(4)$ and $G(3)$; the program also computes the object of $\fl\dslash\Sigma$ from the characters of the modules $\fl^\gamma$ and compares it with \Cref{tab:exceptional}.

\section{The exceptional algebras}\label{sec:exceptional}

\Cref{tab:exceptional} lists the $39$ simple strongly semisimple Lie algebras that are not of the form $\fsl(Y)$ or $\fso(W)$. For each of them we give one Dynkin diagram, chosen among the objects of its Weyl groupoid with as many even circles without squares as possible; the multiplicities of $(\one,X,\Pi,\Pi X)$ in the object $\fg$; the type of the Lie algebra $\fg_{\cl}$, where $\Bbbk$ stands for a one-dimensional centre; the numbers of positive real roots and of positive roots; the root system, in the notation of \Cref{sec:root-systems}, or its number in \cite{CH}*{Appendix B} if it is sporadic; and the number of Dynkin diagrams of $\fg$ up to renumbering. The algebras $\fv_{r,k}$ are numbered in the order of the table.

{\small
\setlength{\tabcolsep}{2.5pt}
\begin{longtable}{l c c c c c c}
\caption{The exceptional simple strongly semisimple Lie algebras in $\Ver5$.}\label{tab:exceptional}\\
 & diagram & object & $\fg_{\cl}$ & roots & system & $\#$\\\hline
\endfirsthead
 & diagram & object & $\fg_{\cl}$ & roots & system & $\#$\\\hline
\endhead
\input{generated/tab_exceptional.tex} 
\end{longtable}
}

\begin{remark}
The root system of $\fv_{3,9}$ is $C_3$. It is the only exceptional algebra of rank at least three whose root system belongs to the series, and the reason why \Cref{prop:series}\ref{it:series-BC} starts in rank four. In rank two, $\fv_{2,7}$ has the root system $B_2$ and $\fv_{2,10}$ the root system $P_5$; the other exceptional algebras have six positive real roots, on $G_2$ or $P_6$.
\end{remark}

\section{Coordinate algebras and contraction of diagrams}\label{sec:folding}

\subsection{Semisimplification}\label{sec:semisimplification}
Let $L(m)$ be the simple module of highest weight $m$ over the algebraic group $\mathrm{SL}_2$. For $m\leq4$ it is $S^mL(1)$, and it is a tilting module. The tilting modules form a symmetric monoidal category whose semisimplification is $\Ver5$ \cite{Ostrik}*{\S4.3.2}; we write
\[
 \sS\colon\operatorname{Tilt}(\mathrm{SL}_2)\longrightarrow\Ver5,\qquad
 L(0),\ L(1),\ L(2),\ L(3),\ L(4)\ \longmapsto\ \one,\ \Pi X,\ X,\ \Pi,\ 0,
\]
for the corresponding symmetric monoidal functor. For a finite set $U$, the tilting modules of $\mathrm{SL}_2^U$ are the direct sums of external tensor products of tilting modules of the factors, and we use the symmetric monoidal functor
\[
 \sS_U\colon\sVec\boxtimes\operatorname{Tilt}(\mathrm{SL}_2^U)\longrightarrow\Ver5,\qquad
 V\otimes\mathop{\boxtimes}_{u\in U}T_u\longmapsto V\otimes\bigotimes_{u\in U}\sS(T_u).
\]
A Lie algebra in the source is a Lie superalgebra $\fl$ with an action of $\mathrm{SL}_2^U$ by automorphisms for which it is a tilting module. Then $\sS_U(\fl)$ is a Lie algebra in $\Ver5$ with Killing form $\sS_U(K_\fl)$, which is non-degenerate if $K_\fl$ is \cite{ACEOPS}*{Proposition 4.11}. For example $\ff=\sS(\fsl_2)$ and $K_\ff=\sS(K_{\fsl_2})$. The functor $\sS_U$ does not change if the action is restricted to the diagonal copy of $\mathrm{SL}_2$; this is the form in which semisimplification with respect to a nilpotent element is used in \cites{APS1,Kannan}.

\subsection{The coordinate algebra}\label{sec:coordinate}
Every object of $\Ver5=\Ver5^+\boxtimes\sVec$ is uniquely of the form $V_0\oplus X\otimes V_1$ with $V_0,V_1\in\sVec$, and the spaces $\Hom(X\otimes X,X)$ and $\Hom(X\otimes X,\one)$ are lines, spanned by the bracket and by the Killing form of $\ff\cong X$. Hence a Lie algebra $\fg$ in $\Ver5$ has the form
\begin{equation}\label{eq:g0A}
 \fg=\fg_0\oplus\ff\otimes A,\qquad \fg_0,\ A\in\sVec,
\end{equation}
with bracket
\begin{equation}\label{eq:bracket-A}
 [d,d']\in\fg_0,\qquad [d,x\otimes a]=x\otimes d\cdot a,\qquad [x\otimes a,y\otimes b]=[x,y]\otimes ab+K_\ff(x,y)\,D(a,b),
\end{equation}
for $d,d'\in\fg_0$, $x,y\in\ff$ and $a,b\in A$. Since the bracket of $\ff$ is antisymmetric and $K_\ff$ is symmetric, the product $ab$ of $A$ is supercommutative and $D\colon A\otimes A\to\fg_0$ is super-antisymmetric. We call $A$ the \emph{coordinate algebra} of $\fg$. Identities such as \eqref{eq:bracket-A} are identities between morphisms; we write them on elements, for even $a$, $b$, and in general the usual signs are inserted.

\begin{lemma}\label{lem:fib-identities}
The following identities hold between morphisms $\ff^{\otimes3}\to\ff$:
\begin{align}\label{eq:fib}
 [[x,y],z]&=\tfrac12\bigl(K_\ff(y,z)\,x-K_\ff(x,z)\,y\bigr), &
 K_\ff(x,y)\,z+K_\ff(y,z)\,x+K_\ff(z,x)\,y&=0 .
\end{align}
Any two of the three terms of the second identity form a basis of $\Hom(\ff^{\otimes3},\ff)$.
\end{lemma}
\begin{proof}
Since $X^{\otimes3}\cong\one\oplus2X$, the space $H=\Hom(\ff^{\otimes3},\ff)$ is two-dimensional. The transposition of the first two factors acts on $H$ with eigenvalues $1$ and $-1$, by the decomposition $X\otimes X=S^2X\oplus\Lambda^2X=\one\oplus X$, and the eigenvectors are $K_\ff(x,y)z$ and $[[x,y],z]$. By the Jacobi identity of $\ff$ the latter is not antisymmetric in $(y,z)$. Hence $H$ is the irreducible two-dimensional representation of the symmetric group $S_3$. It has no invariants, which gives the second identity, and the three terms of that identity span $H$. Both sides of the first identity are antisymmetric in $(x,y)$, hence proportional: $\ad[x,y]=c\,\bigl(x\otimes K_\ff(y,-)-y\otimes K_\ff(x,-)\bigr)$. Composing with $\ad w$ and taking traces we get $K_\ff([x,y],w)=2c\,K_\ff([x,y],w)$, so $c=\tfrac12$.
\end{proof}

\begin{proposition}\label{prop:coordinate}
The bracket \eqref{eq:bracket-A} satisfies the Jacobi identity if and only if
\begin{enumerate}[leftmargin=*,label=\rm{(\alph*)}]
\item\label{it:coord-a} $\fg_0$ is a Lie superalgebra, $A$ is a $\fg_0$-module, and the product of $A$ and the map $D$ are $\fg_0$-equivariant;
\item\label{it:coord-b} $D(ab,c)+D(bc,a)+D(ca,b)=0$;
\item\label{it:coord-c} the map $\Delta(a,b,c)\coloneqq D(a,b)\cdot c-\tfrac12\bigl(a(bc)-b(ac)\bigr)$ is alternating.
\end{enumerate}
\end{proposition}
\begin{proof}
The Jacobi identity for three arguments not all in $\ff\otimes A$ is \ref{it:coord-a}. By \eqref{eq:fib},
\begin{multline*}
 [[x\otimes a,y\otimes b],z\otimes c]=\tfrac12\bigl(K_\ff(y,z)x-K_\ff(x,z)y\bigr)\otimes(ab)c\\
 +K_\ff([x,y],z)\,D(ab,c)+K_\ff(x,y)\,z\otimes D(a,b)\cdot c .
\end{multline*}
We sum over the cyclic permutations. The component in $\fg_0$ is the left-hand side of \ref{it:coord-b} times $K_\ff([x,y],z)$, which is cyclically invariant and not zero. The component in $\ff\otimes A$ is
\[
 K_\ff(x,y)\,z\otimes\Delta(a,b,c)+K_\ff(y,z)\,x\otimes\Delta(b,c,a)+K_\ff(z,x)\,y\otimes\Delta(c,a,b).
\]
By \Cref{lem:fib-identities} it vanishes if and only if $\Delta(a,b,c)=\Delta(b,c,a)=\Delta(c,a,b)$, and $\Delta$ is antisymmetric in its first two arguments.
\end{proof}

\begin{remark}\label{rem:weak-jordan}
For a Lie algebra $\fl=\fl_0\oplus\fsl_2\otimes A$ over a field the three terms of the second identity in \eqref{eq:fib} are linearly independent, and \ref{it:coord-c} becomes $\Delta=0$: then $D(a,b)$ acts on $A$ as $\tfrac12[L_a,L_b]$, where $L_a$ is the multiplication by $a$, the algebra $A$ is Jordan and $\fl$ is a Tits--Kantor--Koecher algebra of $A$ \cites{Tits,BZe}. In $\Ver5$ the alternating map $\Delta$ survives; see \Cref{ex:albert}. If $\fg_0=0$, then \ref{it:coord-c} says that $A$ is associative, which is the argument of \cite{SC}*{Proposition 3.8}; see also \cite{Newton}*{Lemma 4.4}. Lie algebras with underlying object $m\cdot\one\oplus n\,X$ and a weakening of the Jordan identity are studied in \cite{KT}.
% CHECK: compare (b), (c) with the definition of weak Jordan algebra in [KT] (chapter with Etingof and Ostrik); we could not consult that text. Also check [Newton], Lemma 4.4.
\end{remark}

\begin{proposition}\label{prop:idempotents}
Let $\fg=\fg_0\oplus\ff\otimes A$ be strongly semisimple, with split Cartan subalgebra $\fh=\ft\oplus\bigoplus_{u\in U}\ff_u$.
\begin{enumerate}[leftmargin=*,label=\rm{(\alph*)}]
\item\label{it:idem-a} We have $\ft\subseteq\fg_0$ and $\ff_u=\ff\otimes e_u$, where the $e_u\in A_{\bar0}$ are orthogonal idempotents with $D(e_u,e_v)=0$. Their sum $e$ is a unit of $A$, and $\fg_0\cdot e=0$, $D(e,A)=0$.
\item\label{it:idem-b} Let $\fg_\beta\cong M(\beta,\varepsilon,J)$ be a root space. If $J=\emptyset$, it lies in $\fg_0$. If $J=\{u\}$, it is $\ff\otimes a$ with $e_ua=a$. If $J=\{u,v\}$, it is $\Bbbk d\oplus\ff\otimes a$ with $d\in\fg_0$ and $e_ua=e_va=\tfrac12a$. If $|J|=3$, it is the sum of a line in $\fg_0$ and of $\ff\otimes A_\beta$ with $\dim A_\beta=2$. In all cases $e_va=0$ for $v\notin J$.
\end{enumerate}
\end{proposition}
\begin{proof}
\ref{it:idem-a} The torus $\ft$ lies in $\fg_{\cl}\subseteq\fg_0$. The ideal $\ff_u$ of $\fh$ is isomorphic to $\ff$, so there is $e_u\in A_{\bar0}$ such that $x\mapsto x\otimes e_u$ is an isomorphism of Lie algebras $\ff\to\ff_u$. By \eqref{eq:bracket-A} this means $e_u^2=e_u$, and $[\ff_u,\ff_v]=0$ means $e_ue_v=0$ and $D(e_u,e_v)=0$. By \Cref{thm:SC}\ref{it:SC-h}, $\ff\otimes e$ acts on $\fg$ by the canonical action, which is the adjoint action of $\ff$ on the first factor of $\ff\otimes A$ and zero on $\fg_0$. Comparing with \eqref{eq:bracket-A} gives the last assertion.

\ref{it:idem-b} The multiplicities of $\one$ and $X$ in $X^{\otimes J}$ are $(1,0)$, $(0,1)$, $(1,1)$ and $(1,2)$ for $|J|=0,1,2,3$. If $v\notin J$, then $\ff_v$ acts by zero on $\fg_\beta$, so $e_v$ annihilates its part $A_\beta$ in $A$, and $\sum_{u\in J}e_u$ acts on $A_\beta$ as the identity. For $J=\{u,v\}$, the transposition of the two factors of $X_J=X\otimes X$ exchanges the actions of $\ff_u$ and $\ff_v$ and acts by $-1$ on the summand $X$; hence $e_u$ and $e_v$ act on the line $A_\beta$ by the same scalar.
\end{proof}

Thus the squares of a Dynkin diagram are orthogonal idempotents of the coordinate algebra with sum $1$, and the root spaces with $|J|\leq2$ lie in its Peirce spaces for the eigenvalues $1$ and $\tfrac12$.

\subsection{Contraction of a Dynkin diagram}\label{sec:contraction}
Let $\widetilde\cD=(\tilde\varepsilon,\widetilde G)$ be a strongly semisimple Cartan datum of rank $n$ without squares, and $\fl=\fg(\widetilde\cD)$. Thus $\fl$ is a strongly semisimple Lie superalgebra, with a Cartan subalgebra $\tilde\ft$ in $\Vec$, simple roots $\tilde\alpha_1,\dots,\tilde\alpha_n$ of parities $\tilde\varepsilon_i$ and $\tilde g_{ij}=(\tilde\alpha_i,\tilde\alpha_j)$; its roots $\tilde\varDelta$ lie in $\tilde Q=\bigoplus_i\Z\tilde\alpha_i$ and its root spaces are lines. Let $G=\Aut(\fl)^\circ$. It is a reductive group with Lie algebra $\fl_{\bar0}$, and the torus $T=\Hom(\tilde Q,\mathbb G_m)$, acting on $\fl$ through the grading, is a maximal torus of $G$ \cite{SC}*{Proposition 4.5, Theorem 4.6}. For a root $\alpha$ of $(G,T)$ we denote by $\alpha^\vee$ its coroot and by $\langle\beta,\alpha^\vee\rangle\in\Z$ the pairing with $\beta\in\tilde Q$.

A set $\Sigma\subseteq\{1,\dots,n\}$ is \emph{contractible} if $\tilde\varepsilon_s=0$ for $s\in\Sigma$ and the sub-datum on $\Sigma$ is a disjoint union of data of type $A_1$, that is, one vertex, and of type $A_2$, that is, two vertices $s',s''$ with $\tilde g_{s's'}=\tilde g_{s''s''}=-2\tilde g_{s's''}$. Let $U$ be the set of these components, and $n_u=\tilde g_{ss}$ for $s\in u$. For $u\in U$ the root spaces $\fl_{\pm\tilde\alpha_s}$, $s\in u$, generate a subalgebra $\mathfrak k_u$ isomorphic to $\fsl_2$ or $\fsl_3$, and the corresponding root subgroups generate a subgroup of $G$ with simply connected cover $\widetilde K_u\cong\mathrm{SL}_2$ or $\mathrm{SL}_3$. These subgroups commute, so $\widetilde K=\prod_u\widetilde K_u$ acts on $\fl$. Let
\[
 \varphi\colon\mathrm{SL}_2^U\longrightarrow\widetilde K
\]
be the identity on the factors of type $A_1$ and the principal homomorphism $\mathrm{SL}_2\to\mathrm{SL}(L(2))=\mathrm{SL}_3$ on those of type $A_2$. Let $\varPhi_\Sigma=\tilde\varDelta\cap\Z\Sigma$ be the root system of $\mathfrak k=\bigoplus_u\mathfrak k_u$, and
\[
 \ft=\{h\in\tilde\ft:\ \tilde\alpha_s(h)=0\text{ for all }s\in\Sigma\},\qquad Q=\tilde Q/\Z\Sigma,
\]
so that $\ft^*=Q\otimes_\Z\Bbbk$. For $\gamma\in Q$ let $\fl^\gamma$ be the sum of the $\fl_\beta$ with $\beta\in\gamma$, where $\fl_0=\tilde\ft$. The $\fl^\gamma$ are $\widetilde K$-submodules of $\fl$, because $\widetilde K$ commutes with the subtorus of $T$ with character group $Q$. The form $\widetilde G$ is non-degenerate on the span of the $\tilde\alpha_s$, $s\in\Sigma$, so $\tilde\ft$ is the orthogonal sum of $\ft$ and of the span of the coroots of $\Sigma$, and $\fl^0=\ft\oplus\mathfrak k$.

We say that $\Sigma$ satisfies condition \eqref{eq:F} if, for all $\beta\in\tilde\varDelta$ and $\alpha\in\varPhi_\Sigma$,
\begin{equation}\label{eq:F}\tag{F}
 |\langle\beta,\alpha^\vee\rangle|\leq\begin{cases}3,&\text{$\alpha$ in a component of type $A_1$,}\\2,&\text{$\alpha$ in a component of type $A_2$.}\end{cases}
\end{equation}

\begin{lemma}\label{lem:tilting}
Assume \eqref{eq:F}. Then $\fl$ is a semisimple $\widetilde K$-module. For $\gamma\neq0$ the simple summands of $\fl^\gamma$ are external tensor products of modules $L(m)$, $m\leq3$, of the factors $\mathrm{SL}_2$ and of the trivial module, the natural module $V$, its symmetric square $S^2V$ and their duals for the factors $\mathrm{SL}_3$. Under the principal $\mathrm{SL}_2$ we have $V\cong V^*\cong L(2)$, $S^2V\cong S^2V^*\cong L(0)\oplus L(4)$ and $\fsl_3\cong L(2)\oplus L(4)$. In particular $\varphi^*\fl$ is a tilting module.
\end{lemma}
\begin{proof}
By \eqref{eq:F}, the highest weight $\lambda=(\lambda_u)$ of a composition factor of $\fl$ satisfies $\langle\lambda_u,\alpha^\vee\rangle\leq3$, respectively $\leq2$, for the positive roots $\alpha$ of $\widetilde K_u$; these are the highest weights of the modules listed and of the adjoint module of $\mathrm{SL}_3$. They satisfy $\langle\lambda_u+\rho,\alpha_0^\vee\rangle<5$ for the highest root $\alpha_0$, so they lie in the bottom alcove. By the linkage principle there are no extensions between different simple modules with highest weights in the bottom alcove, and simple modules have no self-extensions \cite{Jan}*{II.6.17, II.2.12}. Hence $\fl$ is semisimple. For $\gamma\neq0$ the weight spaces of the maximal torus of $\widetilde K$ on $\fl^\gamma$ are root spaces of $\fl$, hence lines, whereas the zero weight of the adjoint module of $\mathrm{SL}_3$ has multiplicity two; so this module does not occur in $\fl^\gamma$. The modules listed are Weyl modules, so their characters are those of characteristic zero, and their restrictions to the principal $\mathrm{SL}_2$ have weights at most $4$. The weights $0,\dots,4$ of $\mathrm{SL}_2$ are pairwise not linked, so these restrictions are semisimple as well.
\end{proof}

\begin{definition}\label{def:contraction}
Let $\Sigma$ be a contractible set satisfying \eqref{eq:F}. The \emph{semisimplification of $\fl$ at $\Sigma$} is the Lie algebra $\fl\dslash\Sigma\coloneqq\sS_U(\varphi^*\fl)$ in $\Ver5$. The \emph{contraction} of $\widetilde\cD$ at $\Sigma$ is the Cartan datum $\widetilde\cD\dslash\Sigma=(\varepsilon,J,G,a)$ on the vertices $i\notin\Sigma$, defined as follows. For $i\notin\Sigma$ and $s\in\Sigma$ let $m_{is}=-\langle\tilde\alpha_i,\tilde\alpha_s^\vee\rangle\in\{0,1,2,3\}$, the residue of $-2\tilde g_{is}/\tilde g_{ss}$; for $u=\{s\}$ of type $A_1$ put $m_{iu}=m_{is}$.
\begin{itemize}[leftmargin=*]
\item $J_i$ consists of the $u=\{s\}$ of type $A_1$ with $m_{iu}\in\{1,2\}$ and of the $u=\{s',s''\}$ of type $A_2$ with $m_{is'}+m_{is''}=1$; the set of squares is $\bigcup_iJ_i$.
\item $\varepsilon_i=\tilde\varepsilon_i+\#\{u\text{ of type }A_1:\ m_{iu}\text{ odd}\}$.
\item $a_u=2n_u$ if $u$ is of type $A_1$, and $a_u=n_u/2$ if $u$ is of type $A_2$.
\item $g_{ij}=\tilde g_{ij}-\sum_{u\in U}\pi_u(i,j)$, where $\pi_u(i,j)=\tfrac14\,n_u\,m_{iu}m_{ju}$ if $u$ is of type $A_1$, and
\[
 \pi_u(i,j)=\tfrac13\,n_u\,(m_{is'}m_{js'}+m_{is''}m_{js''})+\tfrac16\,n_u\,(m_{is'}m_{js''}+m_{is''}m_{js'})
\]
if $u=\{s',s''\}$ is of type $A_2$.
\end{itemize}
\end{definition}

In the Dynkin diagram, each component of $\Sigma$ is contracted to a square, joined to the circles $i$ for which the component acts on $\fl_{\tilde\alpha_i}$ through $L(1)$ or $L(2)$, respectively through $V$ or $V^*$; a circle changes parity for each $L(1)$ or $L(3)$. A component that is not joined to any circle disappears from the diagram.

\begin{theorem}\label{thm:folding}
Let $\Sigma$ be a contractible set satisfying \eqref{eq:F}, and $\fg=\fl\dslash\Sigma$. Then:
\begin{enumerate}[leftmargin=*,label=\rm{(\alph*)}]
\item\label{it:fold-a} $\fg$ is strongly semisimple, and $\fh=\ft\oplus\bigoplus_{u\in U}\ff_u$ with $\ff_u=\sS_U(\mathfrak k_u)\cong\ff$ is a split Cartan subalgebra. In particular the rank of $\fg$ is $n-|\Sigma|$.
\item\label{it:fold-b} The root grading of $\fg$ is the grading by $Q$ with $\fg_\gamma=\sS_U(\fl^\gamma)$. For $\gamma\neq0$ the $\widetilde K$-module $\fl^\gamma$ is zero or simple. The classes $\alpha_i$ of the $\tilde\alpha_i$, $i\notin\Sigma$, are the simple roots of $\fg$ for the positive system formed by the classes of the positive roots. In particular no root of $\fl$ outside $\varPhi_\Sigma$ vanishes on $\ft$.
\item\label{it:fold-c} $\fg\cong\ff^{\,k}\times\fg(\widetilde\cD\dslash\Sigma)$, where $k$ is the number of components of $\Sigma$ that are not squares of $\widetilde\cD\dslash\Sigma$. In particular $\widetilde\cD\dslash\Sigma$ is strongly semisimple.
\end{enumerate}
\end{theorem}
\begin{proof}
By \Cref{lem:tilting}, $\varphi^*\fl$ is a Lie algebra in $\sVec\boxtimes\operatorname{Tilt}(\mathrm{SL}_2^U)$, so $\fg$ is a Lie algebra in $\Ver5$ with non-degenerate Killing form $\sS_U(K_\fl)$. It is graded by $Q$ with $\fg_\gamma=\sS_U(\fl^\gamma)$, the torus $\ft$ acts on $\fg_\gamma$ through the image of $\gamma$ in $\ft^*$, and $\fg_0=\ft\oplus\bigoplus_u\ff_u$. If $u$ is of type $A_1$, then $\ff_u=\sS(\fsl_2)=\ff$. If $u$ is of type $A_2$, then $\varphi^*\mathfrak k_u=L(2)\oplus L(4)$, where $L(2)$ is the image of $\fsl_2$, a subalgebra; hence $\sS(\fsl_2)\to\ff_u$ is an isomorphism of Lie algebras.

\emph{The Cartan subalgebra.} Let $T'\subseteq\Aut(\fg)$ be the image of the torus $\Hom(Q,\mathbb G_m)$, acting through the grading. Then $\operatorname{Lie}T'=\ad\ft$ and $\fg^{T'}=\fg_0$. Let $T''\supseteq T'$ be a maximal torus of $\Aut(\fg)^\circ$. By \cite{SC}*{Corollary 4.7, Theorem 5.3} it is the torus of a split Cartan subalgebra $\fh'$ of $\fg$, that is, $\operatorname{Lie}T''=\ad\fh'_{\cl}$ and $\fh'=\fg^{T''}$. Then $\fh'\subseteq\fg^{T'}=\fg_0$, so $\fh'_{\cl}\subseteq(\fg_0)_{\cl}=\ft$ and $\operatorname{Lie}T''\subseteq\operatorname{Lie}T'$. Hence $T''=T'$ and $\fh'=\fg_0$. This proves \ref{it:fold-a}, and the $Q$-grading is the grading of \Cref{thm:SC}\ref{it:SC-grading}; the last assertion of \ref{it:fold-b} is then \Cref{thm:SC}\ref{it:SC-mod5}.

\emph{The root spaces.} By \Cref{thm:SC}\ref{it:SC-simple}, each $\fg_\gamma\neq0$ with $\gamma\neq0$ is a simple $\fh$-module. A decomposition of $\fl^\gamma$ into simple $\widetilde K$-modules is a decomposition into $\fl^0$-submodules, and by \Cref{lem:tilting} the functor $\sS_U$ does not vanish on any summand. Hence $\fl^\gamma$ is simple. The classes of the roots in $\tilde\varDelta\setminus\varPhi_\Sigma$ have coefficients in the $\alpha_i$ that are all non-negative or all non-positive, and the $\alpha_i$ are roots of $\fg$, as we show next. So the $\alpha_i$ are the basis of \Cref{thm:SC}\ref{it:SC-recognition} for a linear form that is positive on them, which proves \ref{it:fold-b}.

\emph{The simple root spaces.} Let $i\notin\Sigma$ and let $e_i$ span $\fl_{\tilde\alpha_i}$. It lies in the simple module $\fl^{\alpha_i}$ and it is annihilated by the root vectors of the negative roots in $\varPhi_\Sigma$, since $\tilde\alpha_i-\beta$ is not a root for $\beta\in\varPhi_\Sigma$ positive. So $e_i$ is a lowest weight vector of $\fl^{\alpha_i}$, of weight $-m_{is}$ on the coroot of $s\in\Sigma$. By \Cref{lem:tilting} the factor $\widetilde K_u$ acts on $\fl^{\alpha_i}$ through $L(m_{iu})$ if $u$ is of type $A_1$, and through the trivial module, $V$ or $V^*$, $S^2V$ or $S^2V^*$ if $u=\{s',s''\}$ is of type $A_2$ and $m_{is'}+m_{is''}$ is $0$, $1$, $2$. Applying $\sS_U$,
\[
 \fg_{\alpha_i}\cong\Pi^{\varepsilon_i}\otimes X^{\otimes J_i}
\]
as objects, with $\varepsilon_i$ and $J_i$ as in \Cref{def:contraction}. The factor $\ff_u$ acts by zero on $\fg_{\alpha_i}$ if $u\notin J_i$, because $\Hom(X,\one)=0$. If $u\in J_i$ it does not: the action of $\varphi^*\mathfrak k_u\supseteq L(2)$ on $L(1)$ or $L(2)$ restricts to a split epimorphism $L(2)\otimes L(m)\to L(m)$ of tilting modules, $m=1,2$, which is not killed by $\sS$. By \Cref{lem:anchored}, $\fg_{\alpha_i}\cong M(\alpha_i,\varepsilon_i,J_i)$.

\emph{The forms.} Since $K_\fg|_\ft=K_\fl|_\ft$ and $\tilde\ft=\ft\perp\ft^\perp$, the dual form satisfies $(\alpha_i,\alpha_j)=\tilde g_{ij}-(\mu_i,\mu_j)$, where $\mu_i$ is the orthogonal projection of $\tilde\alpha_i$ on the span of the $\tilde\alpha_s$, $s\in\Sigma$. For $u=\{s\}$ the component of $\mu_i$ is $-\tfrac12m_{is}\tilde\alpha_s$, and for $u=\{s',s''\}$ it is $-m_{is'}\varpi'-m_{is''}\varpi''$, where the fundamental weights satisfy $(\varpi',\varpi')=(\varpi'',\varpi'')=n_u/3$ and $(\varpi',\varpi'')=n_u/6$. This gives $g_{ij}$. Let $h_s\in\tilde\ft$ be the coroot of $s\in\Sigma$. Then $K_\fl(h_s,h_s)=4/\tilde g_{ss}$ and $K_\fl(h_{s'},h_{s''})=4\tilde g_{s's''}/(\tilde g_{s's'}\tilde g_{s''s''})$, while $K_{\fsl_2}(h,h)=8$ for the coroot $h$ of $\fsl_2$. If $u=\{s\}$, the differential of $\varphi$ sends $h$ to $h_s$, so $K_\fl$ restricts to $(2n_u)^{-1}K_{\fsl_2}$ on $\fsl_2$. If $u=\{s',s''\}$, it sends $h$ to $2h_{s'}+2h_{s''}$, of norm $16/n_u$, so $K_\fl$ restricts to $(2/n_u)K_{\fsl_2}$. Applying $\sS$ we get $K_\fg|_{\ff_u}=a_u^{-1}K_\ff$ with $a_u$ as in \Cref{def:contraction}. Now \ref{it:fold-c} is \Cref{thm:data}\ref{it:data-b}.
\end{proof}

\begin{remark}\label{rem:F}
Condition \eqref{eq:F} holds for every contractible set of every Dynkin diagram of $\fsl(m|n)$, $\mathfrak{osp}(m|2n)$, $G(3)$, $F(4)$, $\mathfrak g_2$, $\mathfrak f_4$, $\mathfrak e_6$ and $\mathfrak e_7$. Indeed, their root systems are those of characteristic zero, and the pairings $\langle\beta,\alpha^\vee\rangle=\pm3$ occur only for a short root $\alpha$ of $\mathfrak g_2$ or of the summand $\mathfrak g_2$ of $G(3)_{\bar0}$, which does not lie in a contractible component of type $A_2$. By \Cref{thm:A} every strongly semisimple Lie superalgebra is a product of such algebras. For $\Sigma$ a single vertex, the root system and the triangular decomposition of the semisimplification were determined in \cite{APS1}.
\end{remark}

\subsection{The exceptional algebras}\label{sec:exceptional-folding}
We number the simple roots of $\mathfrak e_6$, $\mathfrak e_7$, $\mathfrak f_4$, $\mathfrak g_2$ as in Bourbaki; thus $\alpha_1,\alpha_2$ are long in $\mathfrak f_4$ and $\alpha_2$ is long in $\mathfrak g_2$. The form on the roots dual to the Killing form gives the long roots the norm $1/h^\vee$, which is $2$ for $\mathfrak e_7$, $3$ for $\mathfrak e_6$ and $4$ for $\mathfrak f_4$, $\mathfrak g_2$ in $\F$. For $F(4)$ we write the roots as $\pm\epsilon_i\pm\epsilon_j$, $\pm\epsilon_i$, $\pm\delta$ and $\tfrac12(\pm\epsilon_1\pm\epsilon_2\pm\epsilon_3\pm\delta)$ with $(\epsilon_i,\epsilon_j)=\delta_{ij}$ and $(\delta,\delta)=-3$, as in \cite{Kac}; this form is dual to the Killing form over $\F$. We use the bases
\begin{align*}
 B_1&=\{\delta,\ \tfrac12(-\delta-\epsilon_1+\epsilon_2+\epsilon_3),\ \epsilon_1-\epsilon_2,\ \epsilon_2-\epsilon_3\},\\
 B_2&=\{\delta,\ \tfrac12(-\delta+\epsilon_1-\epsilon_2-\epsilon_3),\ \epsilon_3,\ \epsilon_2-\epsilon_3\},\\
 B_3&=\{\epsilon_1-\epsilon_2,\ \tfrac12(\delta-\epsilon_1+\epsilon_2-\epsilon_3),\ \tfrac12(-\delta+\epsilon_1+\epsilon_2-\epsilon_3),\ \epsilon_3\}.
\end{align*}
For $G(3)$ the roots are $\epsilon_i-\epsilon_j$, $\pm\epsilon_i$, $\pm2\delta$, $\pm\delta$ and $\pm\epsilon_i\pm\delta$ with $\epsilon_1+\epsilon_2+\epsilon_3=0$; the form dual to the Killing form is $(\epsilon_i,\epsilon_j)=2-6\delta_{ij}$, $(\delta,\delta)=4$ over $\F$, and we use the base $\{\delta,\ \epsilon_1-\delta,\ \epsilon_2-\epsilon_1\}$.

\begin{theorem}\label{thm:realization}
Each of the $33$ algebras $\fv_{r,k}$ is the semisimplification $\fl\dslash\Sigma$ of one of the Lie superalgebras $\mathfrak e_7$, $\mathfrak e_6$, $\mathfrak f_4$, $\mathfrak g_2$, $F(4)$, $G(3)$ at the contractible set $\Sigma$ given in \Cref{tab:foldings}, and its Dynkin diagram in \Cref{tab:exceptional} is the contraction at $\Sigma$ of the Dynkin diagram of $\fl$. Moreover:
\begin{enumerate}[leftmargin=*,label=\rm{(\alph*)}]
\item\label{it:real-E} For $\mathfrak e_7$ and $\mathfrak e_6$ the classes of non-empty contractible sets under the Weyl group, that is, the classes of Levi subalgebras of type $A_1^aA_2^b$, are $11$ and $8$ in number. Their semisimplifications are simple and pairwise non-isomorphic; they are the $19$ algebras of \Cref{tab:foldings} with $\fl=\mathfrak e_7$ or $\mathfrak e_6$.
\item\label{it:real-F} For $\mathfrak f_4$ there are seven classes. Five give the algebras of the table, and the other two give $\mathfrak f_4\dslash\{3,4\}\cong\mathfrak g_2\times\ff$ and $\mathfrak f_4\dslash(\{1\},\{3,4\})\cong\fv_{1,2}\times\ff$. For $\mathfrak g_2$ there are two classes: $\mathfrak g_2\dslash\{2\}\cong\fv_{1,2}$ and $\mathfrak g_2\dslash\{1\}\cong\mathfrak{osp}(1|2)\times\ff$.
\end{enumerate}
\end{theorem}

{\small
\begin{table}[ht]
\centering
\begin{tabular}{l l l l @{\qquad} l l l l}
 & $\fl$ & type of $\Sigma$ & $\Sigma$ & & $\fl$ & type of $\Sigma$ & $\Sigma$\\\hline
$\fv_{6,1}$ & $\mathfrak e_7$ & $A_1$ & $\{2\}$ & $\fv_{3,1}$ & $\mathfrak f_4$ & $A_1$ & $\{1\}$\\
$\fv_{5,1}$ & & $2A_1$ & $\{2\},\{5\}$ & $\fv_{3,5}$ & & $\widetilde A_1$ & $\{4\}$\\
$\fv_{4,1}$ & & $(3A_1)''$ & $\{2\},\{5\},\{7\}$ & $\fv_{2,6}$ & & $A_1+\widetilde A_1$ & $\{2\},\{4\}$\\
$\fv_{4,2}$ & & $(3A_1)'$ & $\{1\},\{2\},\{5\}$ & $\fv_{2,3}$ & & $A_2$ & $\{1,2\}$\\
$\fv_{3,3}$ & & $4A_1$ & $\{1\},\{2\},\{5\},\{7\}$ & $\fv_{1,3}$ & & $A_2+\widetilde A_1$ & $\{1,2\},\{4\}$\\
$\fv_{5,3}$ & & $A_2$ & $\{1,3\}$ & $\fv_{1,2}$ & $\mathfrak g_2$ & $A_1$ & $\{2\}$\\
$\fv_{4,4}$ & & $A_2+A_1$ & $\{1,3\},\{2\}$ & $\fv_{3,7}$ & $F(4)$, $B_1$ & $A_1$ & $\{\epsilon_1-\epsilon_2\}$\\
$\fv_{3,10}$ & & $A_2+2A_1$ & $\{1,3\},\{5\},\{7\}$ & $\fv_{2,9}$ & & $A_2$ & $\{\epsilon_1-\epsilon_2,\epsilon_2-\epsilon_3\}$\\
$\fv_{2,2}$ & & $A_2+3A_1$ & $\{1,3\},\{2\},\{5\},\{7\}$ & $\fv_{1,1}$ & & $A_2+A_1$ & $\{\epsilon_1-\epsilon_2,\epsilon_2-\epsilon_3\},\{\delta\}$\\
$\fv_{3,4}$ & & $2A_2$ & $\{1,3\},\{6,7\}$ & $\fv_{3,2}$ & $F(4)$, $B_2$ & $A_1$ & $\{\delta\}$\\
$\fv_{2,8}$ & & $2A_2+A_1$ & $\{1,3\},\{6,7\},\{2\}$ & $\fv_{2,5}$ & & $2A_1$ & $\{\epsilon_2-\epsilon_3\},\{\delta\}$\\
$\fv_{5,2}$ & $\mathfrak e_6$ & $A_1$ & $\{2\}$ & $\fv_{3,9}$ & $F(4)$, $B_3$ & $A_1$ & $\{\epsilon_3\}$\\
$\fv_{4,3}$ & & $2A_1$ & $\{2\},\{5\}$ & $\fv_{2,7}$ & & $2A_1$ & $\{\epsilon_1-\epsilon_2\},\{\epsilon_3\}$\\
$\fv_{3,6}$ & & $3A_1$ & $\{1\},\{2\},\{5\}$ & $\fv_{2,4}$ & $G(3)$ & $A_1$ & $\{\epsilon_2-\epsilon_1\}$\\
$\fv_{4,5}$ & & $A_2$ & $\{5,6\}$ & & & & \\
$\fv_{3,8}$ & & $A_2+A_1$ & $\{5,6\},\{2\}$ & & & & \\
$\fv_{2,10}$ & & $A_2+2A_1$ & $\{5,6\},\{2\},\{3\}$ & & & & \\
$\fv_{2,1}$ & & $2A_2$ & $\{1,3\},\{5,6\}$ & & & & \\
$\fv_{1,4}$ & & $2A_2+A_1$ & $\{1,3\},\{5,6\},\{2\}$ & & & &
\end{tabular}
\smallskip
\caption{The algebras $\fv_{r,k}$ as semisimplifications $\fl\dslash\Sigma$. The components of $\Sigma$ are the squares of the diagram in \Cref{tab:exceptional}, with labels $a_u=2(\alpha,\alpha)$ for the components of type $A_1$ and $a_u=\tfrac12(\alpha,\alpha)$ for those of type $A_2$.}\label{tab:foldings}
\end{table}
}

\begin{proof}
By \Cref{rem:F} and \Cref{thm:folding}, $\fl\dslash\Sigma\cong\ff^{\,k}\times\fg(\widetilde\cD\dslash\Sigma)$, and $\widetilde\cD\dslash\Sigma$ is computed by the formulas of \Cref{def:contraction}. For the sets of \Cref{tab:foldings} the result is the diagram of \Cref{tab:exceptional}, and $k=0$. For example, for $\mathfrak g_2$ we have $\tilde g_{11}=3$, $\tilde g_{22}=4$ and $\tilde g_{12}=3$. If $\Sigma=\{2\}$, then $m_{12}=1$, and the contraction has one odd circle with label $3-\tfrac14\cdot4=2$ and one square with label $2\cdot4=3$; this is the diagram of $\fv_{1,2}$. If $\Sigma=\{1\}$, then $m_{21}=3$, and the contraction is an odd circle with label $4-\tfrac14\cdot3\cdot9=1$ and no square, which is the diagram of $\mathfrak{osp}(1|2)$, and $k=1$. The remaining sets of \ref{it:real-F} are computed in the same way. Contractible sets in the same class under the Weyl group are conjugate under $G$ together with the homomorphism $\varphi$, so they have isomorphic semisimplifications. The classes are those of the statement \cite{Carter}*{\S13.1}, and the $19$ algebras of \ref{it:real-E} have different objects in \Cref{tab:exceptional}.
\end{proof}

\begin{corollary}\label{cor:existence}
The diagrams of the algebras $\fv_{r,k}$ in \Cref{tab:exceptional} are strongly semisimple, and the roots of $\fv_{r,k}=\fl\dslash\Sigma$ are the restrictions to $\ft$ of the roots of $\fl$ that do not lie in $\varPhi_\Sigma$. The root space of the class $\gamma$ is $\sS_U(\fl^\gamma)$ for the simple $\widetilde K$-module $\fl^\gamma$.
\end{corollary}

Thus the existence of the algebras $\fv_{r,k}$, their root systems and their objects in \Cref{tab:exceptional} follow from \Cref{thm:folding} and from the restriction of $\fl$ to $\widetilde K$, and do not depend on the computations of \Cref{sec:computations}. The labels of the squares are explained as well: in the algebras coming from $\mathfrak e_7$ the squares of type $A_1$ have label $4$ and those of type $A_2$ label $1$, and for $\mathfrak e_6$ the labels are $1$ and $4$.

\begin{example}\label{ex:albert}
Let $\mathbb A$ be the Albert algebra and $\mathbb O$ the octonion algebra over $\Bbbk$.

(1) The Tits--Kantor--Koecher algebra of $\mathbb A$ is $\mathfrak e_7=\operatorname{Der}(\mathbb A)\oplus\fsl_2\otimes\mathbb A$, with $\operatorname{Der}(\mathbb A)=\mathfrak f_4$ \cites{Tits,Jac}. The weights of $\mathrm{SL}_2$ are at most $2$, and
\[
 \sS(\mathfrak e_7)=\mathfrak f_4\oplus\ff\otimes\mathbb A ,
\]
with coordinate algebra $\mathbb A$, $D(a,b)=\tfrac12[L_a,L_b]$ and $\Delta=0$. Let $e_1,e_2,e_3$ be a frame of primitive idempotents of $\mathbb A$. The subalgebras $\fsl_2\otimes e_u$ commute, they are root subalgebras of $\mathfrak e_7$, and $\fsl_2\otimes1$ is their diagonal. So $\sS(\mathfrak e_7)=\mathfrak e_7\dslash\Sigma$ for $\Sigma$ of type $3A_1$, and the type is $(3A_1)''$ because the weights of the diagonal $\mathrm{SL}_2$ are even. Hence $\sS(\mathfrak e_7)=\fv_{4,1}$. The three squares of its diagram are the idempotents $e_u$, the torus $\ft$ is a Cartan subalgebra of the subalgebra $\fso_8\subset\mathfrak f_4$ annihilating the frame, and the root spaces with $J=\{u,v\}$ are $\Bbbk d\oplus\ff\otimes a$ with $a$ a weight vector of the Peirce space $\mathbb A_{uv}$.

(2) Tits' construction for $\mathbb O$ and the Jordan algebra of $3\times3$ matrices is $\mathfrak e_6=\operatorname{Der}(\mathbb O)\oplus\fsl_3\otimes\mathbb O$, with $\operatorname{Der}(\mathbb O)=\mathfrak g_2$ \cites{Tits,Jac}. For the principal $\mathrm{SL}_2\subset\mathrm{SL}_3$ we have $\fsl_3=L(2)\oplus L(4)$, so
\[
 \sS(\mathfrak e_6)=\mathfrak g_2\oplus\ff\otimes\mathbb O .
\]
Let $e_1,e_2$ be orthogonal idempotents of $\mathbb O$ with $e_1+e_2=1$. The subalgebras $\fsl_3\otimes e_1$ and $\fsl_3\otimes e_2$ commute, and together with the subalgebra $\fsl_3\subset\mathfrak g_2$ annihilating $e_1$ they form the subalgebra of type $3A_2$ of $\mathfrak e_6$. So $\sS(\mathfrak e_6)=\mathfrak e_6\dslash\Sigma$ for $\Sigma$ of type $2A_2$, which is $\fv_{2,1}$. The coordinate algebra is $\mathbb O$ with the product $\tfrac12(ab+ba)$, the Jordan algebra of the norm form, whose Tits--Kantor--Koecher algebra is $\fso_{10}=\fso_7\oplus\fsl_2\otimes\mathbb O$. Here $D$ takes values in $\mathfrak g_2\subsetneq\fso_7$, so $\Delta\neq0$. The map $\Delta$ is $\mathfrak g_2$-equivariant, it vanishes if one argument is $1$, and its values are orthogonal to $1$ by the invariance of the Killing form; hence it is a non-zero multiple of the associator of $\mathbb O$.
\end{example}

\begin{remark}\label{rem:super-foldings}
The other contractible sets of the Dynkin diagrams of $F(4)$ and $G(3)$ give nothing new: for $F(4)$, the set $\{\epsilon_3\},\{\delta\}$ in the base $B_2$ gives $\fv_{2,7}$ again, and for $G(3)$ a short root of $\mathfrak g_2$ gives $\fso(\one\oplus2\,\Pi\oplus2\,\Pi X)$. The algebra $F(4)$ is the Tits--Kantor--Koecher algebra of Kac's Jordan superalgebra $K_{10}$, which in characteristic $5$ is related to the Albert algebra by semisimplification \cite{EEK}; the object $(6,6,4,4)$ of $\fv_{2,7}$ is that of $\operatorname{Der}(K_{10})\oplus\ff\otimes K_{10}$.
% CHECK: we have not verified that fv_{2,7} is the semisimplification of TKK(K_10) at its sl_2; the object agrees, and F(4)//({eps_3},{delta}) = fv_{2,7}.
\end{remark}

\subsection{The classical algebras}
\begin{proposition}\label{prop:classical-folding}
Let $Y=a\cdot\one\oplus b\,\Pi\oplus c\,X\oplus d\,\Pi X$ and $W=a\cdot\one\oplus2b\,\Pi\oplus c\,X\oplus2d\,\Pi X$, the latter with its symmetric form. Put
\[
 \widetilde Y=\Bbbk^{a|b}\oplus L(2)^{\oplus c}\oplus L(1)^{\oplus d},\qquad
 \widetilde W=\Bbbk^{a|2b}\oplus L(2)^{\oplus c}\oplus\bigl(L(1)\otimes\Bbbk^2\bigr)^{\oplus d},
\]
with one factor $\mathrm{SL}_2$ acting on each summand $L(2)$, $L(1)$ or $L(1)\otimes\Bbbk^2$, and with the orthosymplectic form on $\widetilde W$ that is the orthogonal sum of invariant forms of the summands. Then
\[
 \fgl(Y)\cong\sS_U(\fgl(\widetilde Y)),\qquad \fso(W)\cong\sS_U(\mathfrak{osp}(\widetilde W)),
\]
and $\fsl(Y)\cong\sS_U(\fsl(\widetilde Y))$ if $\dim Y\neq0$. Here $\fsl(\widetilde Y)=\fsl(a+3c+2d\,|\,b)$ and $\mathfrak{osp}(\widetilde W)=\mathfrak{osp}(a+3c+4d\,|\,2b)$, and the first is the semisimplification at a contractible set of type $A_2^cA_1^d$.
\end{proposition}
\begin{proof}
We have $\sS_U(\widetilde Y)=Y$ and $\sS_U(\widetilde W)=W$ with its form. The Lie algebras $\fgl(V)=V\otimes V^*$ and $\fso(V)=\Lambda^2V$ are defined in terms of the symmetric monoidal structure and of the form, so they commute with $\sS_U$; the modules involved are tilting because the weights of each factor $\mathrm{SL}_2$ on them are at most $4$. If $\dim Y\neq0$, then $\fsl(\widetilde Y)$ is the orthogonal complement of the identity in $\fgl(\widetilde Y)$.
\end{proof}

The conditions $\dim Y\neq0$ and $\dim W\neq2$ of \Cref{thm:A} are the conditions $m-n\neq0$ and $m-2n\neq2$ for $\fsl(m|n)$ and $\mathfrak{osp}(m|2n)$ to be strongly semisimple. Together with \Cref{thm:folding} and \Cref{thm:realization} this proves \Cref{thm:C}.

\begin{remark}\label{rem:unfolding}
The last assertion of \Cref{thm:C} is deduced from the classification. A proof that every strongly semisimple datum $\cD$ is a contraction $\widetilde\cD\dslash\Sigma$, not using \Cref{thm:A}, would reduce \Cref{thm:A} to the classification of the Lie superalgebras $\fl$ \cite{BGL} and to the enumeration of their contractible sets, as in \Cref{thm:realization}. The candidates for $\widetilde\cD$ are determined by $\cD$ up to finitely many choices, by inverting \Cref{def:contraction}: each square $u$ becomes a vertex of norm $a_u/2$, or two vertices of norm $2a_u$ joined by an edge, and at each incidence one chooses $m_{iu}\in\{1,2\}$, respectively one of the two vertices. In rank one the statement holds: the thirteen diagrams of \Cref{fig:rank-one} are contractions of stars with a centre and arms of type $A_1$ or $A_2$. We do not know how to construct $\fl$ from $\fg$ in general: the functor $\sS_U$ is full but not faithful, and a lift of the bracket of $\fg$ satisfies the Jacobi identity only up to negligible morphisms.
\end{remark}

\end{document}